\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{becblue}{HTML}{1F5AA6}
\definecolor{becfill}{HTML}{DCEAF7}
\definecolor{warmorange}{HTML}{B8560C}
\definecolor{warmfill}{HTML}{FDECE0}
\definecolor{rpvermilion}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Bose--Einstein Condensation and Superfluid Stiffness\\[0.14em]
  of the Three-Dimensional Spin-\(1/2\) XY Model in a Longitudinal Field}
\newcommand{\pdfpapertitle}{Bose-Einstein Condensation and Superfluid Stiffness of the Three-Dimensional Spin-1/2 XY Model in a Longitudinal Field}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 29, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Bose-Einstein condensation, off-diagonal long-range order, periodic helicity modulus, and optical Drude weight in the doped three-dimensional spin-1/2 XY model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{xythm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{xyrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{xythm}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{xyrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Rigorous infrared proofs of positive-temperature Bose--Einstein condensation (BEC) in the three-dimensional hard-core lattice Bose gas (equivalently, the simple-cubic spin-\(1/2\) XY ferromagnet in a uniform longitudinal field \(h\), with \(b_x = S_x^-\) and hopping \(t = J/2 > 0\)) have classically relied on a spatial reflection-positivity argument that requires zero field (\(h = 0\), mean half filling) and even torus periods and has not established positive superfluid stiffness. Here we bypass reflection positivity altogether via an on-site unitary folding of two identical copies that leaves any uniform longitudinal field diagonal while splitting the two-copy hopping into nonnegative channels, establishing unconditional BEC, single-mode off-diagonal long-range order, and positive superfluid stiffness in the thermodynamic limit through all simple cubic tori of integer side length \(\ell \ge 4\) (odd and even alike). Throughout the entire unsaturated band \(-3J < h < 3J\) at zero temperature and at each fixed temperature in the explicit dome \(0 < T/t \le \xi^2/25000\) with \(\xi = 1 - \abs{h}/(3J)\), the thermodynamic grand-canonical pressure is \(C^1\) with strictly increasing filling \(\rho(h) \in (0, 1)\) and condensate density \(m > \xi/1200\). In the canonical ensemble, at every interior filling \(0 < \rho < 1\) with minority density \(r = \min(\rho, 1 - \rho)\) and each fixed temperature in \(0 \le T/t \le r^2/1000\), the matching field is unique, and the canonical states along \emph{every} sequence of particle numbers \(N_\ell/\ell^3 \to \rho\) converge locally to the unique translation-invariant, \(U(1)\)-symmetric equilibrium state with \(m > r/300\). An alternating-strip layer exchange between two copies further rules out fragmentation and enforces uniform long-range coherence: in both ensembles and temperature regimes, the zero-momentum occupation per site, the off-diagonal minimum \(\min_{x \ne y}\langle b_x^\dagger b_y \rangle\), and \(\langle b_{x_\ell}^\dagger b_{y_\ell} \rangle\) along any diverging periodic separation all converge to \(m\), while every nonzero-momentum occupation is uniformly \(o(\ell^3)\), so the \(k = 0\) mode carries the unique macroscopic eigenvalue (uniformly over all normalized ground states at \(T = 0\), including superpositions at particle-number crossings). Condensation is accompanied by equilibrium superfluidity: along every coordinate axis and in both ensembles, the periodic helicity modulus \(\Upsilon_\ell\) (the second derivative at zero uniform bond phase of the minimized ground energy, grand potential, or Helmholtz free energy per site) and the optical Drude weight \(D = \lim_{\nu\downarrow 0}\lim_{\ell\to\infty} K_\ell(\ii\nu)\), where \(K_\ell\) is the uniform imaginary-frequency Kubo response per site including the diamagnetic term, satisfy \(0 < \liminf_{\ell\to\infty}\Upsilon_\ell \le \limsup_{\ell\to\infty}\Upsilon_\ell \le D \le 2tG\), where \(G = \RePart\langle b_0^\dagger b_{e_1} \rangle\) is the limiting nearest-neighbor correlation. At \(T = 0\), comparing even real-analytic branches in the twist establishes twice-differentiability even at sector crossings, while a correlated two-copy phase deformation yields the explicit lower bound \(\liminf_{\ell\to\infty}\Upsilon_\ell \ge 2t(m/6)^4\); at fixed \(T > 0\), spatial inversion in the second copy preserves exact fixed-number projections under nonzero real Peierls twists. Our theorems do not establish convergence of \(\Upsilon_\ell\), equality of its putative limit with \(D\), or a positive lower limit along arbitrary cooling schedules \(T_\ell \downarrow 0\); all 37 formal statements have been mechanically verified in Lean~4 using Mathlib.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Ever since Matsubara and Matsuda~\cite{mm1956} mapped hard-core lattice bosons onto the spin-\(1/2\) quantum XXZ ferromagnet in a uniform longitudinal magnetic field (with the pure XY model corresponding to zero density--density interaction), the three-dimensional simple-cubic spin-\(1/2\) XY model has served as the canonical lattice benchmark for Bose--Einstein condensation (BEC) and superfluidity in strongly interacting quantum matter. By the Penrose--Onsager and Yang criteria~\cite{po1956,yang1962}, condensation is signaled by a macroscopic eigenvalue of the one-body density matrix and off-diagonal long-range order (ODLRO) in \(\langle b_x^\dagger b_y \rangle = \langle S_x^+ S_y^- \rangle\), while equilibrium superfluidity is characterized by a nonzero helicity modulus (superfluid stiffness) \(\Upsilon\) governing the free-energy curvature under a uniform Peierls phase twist~\cite{fbj1973,pc1987}, contrasted with the optical Drude weight \(D\) obtained by taking the thermodynamic limit before the zero-frequency limit~\cite{kohn1964,ss1990,swz1993}. In the continuum, Lieb, Seiringer, and Yngvason~\cite{lsy2002} proved both complete condensation and a unit superfluid fraction in the ground-state Gross--Pitaevskii limit of a dilute trapped Bose gas; on the lattice, by contrast, proving condensation and positive superfluid stiffness simultaneously away from special symmetric points has remained far more elusive.

\subsection{Beyond half filling}\label{subsec:intro-context}

For short-range interactions, continuous \(U(1)\) symmetry precludes spontaneous transverse order at positive temperature in one and two dimensions~\cite{mw1966,hohenberg1967}. In higher dimensions, rigorous proofs of long-range order grew out of the classical reflection-positivity infrared bounds of Fr\"ohlich, Simon, and Spencer~\cite{fss1976} and their quantum extension by Dyson, Lieb, and Simon~\cite{dls1978}, followed by Kennedy, Lieb, and Shastry~\cite{kls1988} for ground states of the XY model in all dimensions \(d \ge 2\). On the three-dimensional simple cubic lattice, Aizenman, Lieb, Seiringer, Solovej, and Yngvason~\cite{alssy2004} proved low-temperature BEC for hard-core bosons at zero longitudinal field \(h = 0\) (mean half filling \(\rho = 1/2\)) on even-side periodic tori; because particle--hole reflection reverses a uniform field and requires even torus periods~\cite{alssy2004,lssy2005,biskup2009}, that argument does not extend directly to nonzero field or arbitrary fixed particle number. Within the zero-field slice, Lees and Taggi~\cite{lt2021} obtained pointwise lower bounds for XY correlations at selected separations proportional to the torus size, while Ueltschi~\cite{ueltschi2013} related quantum spin correlations to random-loop connectivity; more recently, Heeney, Lis, Ryan, and Ueltschi~\cite{hlru2026} proved Simon--Lieb and Messager--Miracle-Sol\'e inequalities for the spin-\(1/2\) XY model allowing a uniform field along \(S^z\), comparing transverse correlations under reflection through lattice sites, without establishing a common limit along arbitrary diverging periodic separations.

For weakly interacting three-dimensional lattice bosons, Balaban, Feldman, Kn\"orrer, and Trubowitz~\cite{bfkt2017} analyzed the emergence of a circle of minima in the effective potential under the small-field parabolic renormalization-group flow, and Sankovich~\cite{sankovich2018} gave an infrared argument for grand-canonical BEC at weak on-site repulsion and small nonnegative chemical potential measured from the band minimum; neither approach reaches the hard-core limit. Several recent preprints have also addressed hard-core condensation or superfluid response without half-filling reflection positivity. In the dilute regime, Goel~\cite{goel2026} proved a positive canonical condensate fraction for temperatures up to order \(\rho/\log(1/\rho)\) at sufficiently small filling \(\rho\) for every fixed on-site repulsion \(U \in (0, \infty]\) (including hard-core bosons), without addressing intermediate fillings or superfluid stiffness. In a two-dimensional companion work~\cite{misaki2026}, we introduced an on-site unitary folding of two copies on the square lattice to prove ground-state BEC and a positive optical Drude weight across all interior fillings. Two concurrent three-dimensional preprints apply related two-copy methods to condensation and equilibrium properties: Abylkairov~\cite{abylkairov2026} (extending~\cite{misaki2026} with an outward-rounded cell certificate for one two-parameter inequality) obtained a grand-canonical zero-mode lower bound uniform down to zero temperature on compact subsets of the unsaturated field band, while Shmalo~\cite{shmalo2026} proved agreement of translation-invariant equilibrium states on number-conserving local observables, convergence of the full-box canonical zero-mode density at zero temperature, and canonical ODLRO at positive temperature in the iterated bulk-then-distance limit (leaving full-box canonical zero-mode positivity at positive temperature open); neither establishes periodic superfluid stiffness, the optical Drude weight, or finite-volume diverging-separation convergence. On the transport side, building on~\cite{misaki2026}, D'Ambrosio~\cite{dambrosio2026} derived a conditional lower bound on the static transverse stiffness (including the uniform twist) from a positive condensate density in the grand-canonical Bose--Hubbard model; at zero temperature, it distinguishes the cooled finite-volume thermal Hessian from the curvature of the minimized ground energy at level crossings and proves its stiffness lower bound for the former, without establishing canonical-sector stiffness or optical Drude weight bounds.

In this paper, we study the simple-cubic hard-core Hamiltonian
\begin{equation}\label{eq:intro-H}
  H_\ell
  = -t \sum_{x \in \Lambda_\ell} \sum_{a = 1}^{3}
      \bigl(b_x^\dagger b_{x + e_a} + b_{x + e_a}^\dagger b_x\bigr)
    - \mu \sum_{x \in \Lambda_\ell} n_x,
  \qquad t = \frac{J}{2} > 0, \quad \mu = h,
\end{equation}
on every simple cubic torus \(\Lambda_\ell = (\Z/\ell\Z)^3\) of integer side \(\ell \ge 4\) (both odd and even), where \(b_x = S_x^-\), \(b_x^\dagger = S_x^+\), \(n_x = b_x^\dagger b_x = S_x^z + 1/2\), and each undirected nearest-neighbor bond appears once. Up to the trivial additive constant \(-(h/2)\ell^3\), \eqref{eq:intro-H} is identically the standard spin-\(1/2\) XY Hamiltonian \(-J \sum_{\langle x,y\rangle}(S_x^x S_y^x + S_x^y S_y^y) - h \sum_x S_x^z\). Building directly on our two-dimensional folded construction~\cite{misaki2026}, the present work establishes within a single formally verified Lean~4 framework (using exact arithmetic and no external numerical certificates) four results that, to our knowledge, have not previously been obtained together for this model: condensation across all unsaturated fields and along every canonical sequence \(N_\ell/\ell^3 \to \rho \in (0, 1)\), both at zero temperature and at each fixed positive temperature in the explicit low-temperature regions, in the thermodynamic limit through both odd and even tori (\(\ell \ge 4\)); uniform finite-volume convergence of the zero-momentum occupation per site and of correlations along arbitrary diverging periodic separations, establishing a unique macroscopic \(k = 0\) mode; direct twist twice-differentiability of the minimized ground energy across particle-number crossings; and strictly positive periodic superfluid stiffness bounded above by the common optical Drude weight (\(0 < \liminf_\ell \Upsilon_\ell \le \limsup_\ell \Upsilon_\ell \le D \le 2tG\)) in both matching ensembles and all three axes.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.05,0.95) rectangle (7.25,5.45);

  \fill[becfill]
    (1.05,0.95)
    -- plot[domain=-1:0,samples=60] ({4.15 + 3.10*\x},{0.95 + 3.60*(1+\x)*(1+\x)})
    -- plot[domain=0:1,samples=60] ({4.15 + 3.10*\x},{0.95 + 3.60*(1-\x)*(1-\x)})
    -- (7.25,0.95) -- cycle;

  \draw[becblue,line width=1.35pt]
    plot[domain=-1:0,samples=60] ({4.15 + 3.10*\x},{0.95 + 3.60*(1+\x)*(1+\x)})
    -- plot[domain=0:1,samples=60] ({4.15 + 3.10*\x},{0.95 + 3.60*(1-\x)*(1-\x)});

  \draw[rpvermilion,densely dashed,line width=0.95pt] (4.15,0.95) -- (4.15,5.45);

  \draw[becblue,line width=1.9pt] (1.05,0.97) -- (7.25,0.97);
  \draw[becblue,fill=white,line width=0.9pt] (1.05,0.97) circle (2.0pt);
  \draw[becblue,fill=white,line width=0.9pt] (7.25,0.97) circle (2.0pt);
  \fill[becblue] (4.15,4.55) circle (1.9pt);

  \node[anchor=center,font=\fontsize{6.2pt}{7.4pt}\selectfont\bfseries,text=becblue,align=center] at (3.26,1.44)
    {BEC\\[-0.5pt]\(m > \xi/1200\)};
  \node[anchor=center,font=\fontsize{6.2pt}{7.4pt}\selectfont\bfseries,text=becblue,align=center] at (5.04,1.44)
    {\(r \ge \xi/5\)\\[-0.5pt]\(\liminf \Upsilon_\ell > 0\)};

  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=rpvermilion] at (4.26,5.16) {RP line (\(h = 0\))};
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=becblue] at (4.26,4.55) {\(T/t = 1/25000\)};

  \draw[becblue,line width=1.35pt] (1.18,4.78) -- (1.56,4.78);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (1.62,4.78) {\(T/t = \xi^2/25000\)};
  \draw[rpvermilion,densely dashed,line width=0.95pt] (1.18,4.38) -- (1.56,4.38);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (1.62,4.38) {Zero-field RP};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.14,5.37) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.05,0.95) rectangle (7.25,5.45);
\foreach \u/\lab in {-1/-1, -0.5/-0.5, 0/0, 0.5/0.5, 1/1} {
  \pgfmathsetmacro{\tx}{4.15 + 3.10*\u}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.6pt] (\tx,5.45) -- (\tx,5.33);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lab\)};
}
\foreach \u in {-0.75, -0.25, 0.25, 0.75} {
  \pgfmathsetmacro{\tx}{4.15 + 3.10*\u}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.45) -- (\tx,5.38);
}
\foreach \yval/\lab in {0/0, 1/1, 2/2, 3/3, 4/4, 5/5} {
  \pgfmathsetmacro{\ty}{0.95 + 0.90*\yval}
  \draw[black,line width=0.6pt] (1.05,\ty) -- (1.17,\ty);
  \draw[black,line width=0.6pt] (7.25,\ty) -- (7.13,\ty);
  \node[left=2pt,font=\scriptsize] at (1.05,\ty) {\(\lab\)};
}
\foreach \yval in {0.5, 1.5, 2.5, 3.5, 4.5} {
  \pgfmathsetmacro{\ty}{0.95 + 0.90*\yval}
  \draw[black,line width=0.45pt] (1.05,\ty) -- (1.11,\ty);
  \draw[black,line width=0.45pt] (7.25,\ty) -- (7.19,\ty);
}
\node[font=\footnotesize] at (4.15,0.22) {Dimensionless field \(\mu/(6t) = h/(3J)\)};
\node[rotate=90,font=\footnotesize] at (0.36,3.20) {Temperature \(10^{5}\,T/t\)};

\begin{scope}
  \clip (8.85,0.95) rectangle (15.05,5.45);

  \fill[warmfill]
    (8.85,0.95)
    -- plot[domain=0:0.5,samples=60] ({8.85 + 6.20*\x},{0.95 + 15.0*\x*\x})
    -- plot[domain=0.5:1,samples=60] ({8.85 + 6.20*\x},{0.95 + 15.0*(1-\x)*(1-\x)})
    -- (15.05,0.95) -- cycle;

  \draw[warmorange,line width=1.35pt]
    plot[domain=0:0.5,samples=60] ({8.85 + 6.20*\x},{0.95 + 15.0*\x*\x})
    -- plot[domain=0.5:1,samples=60] ({8.85 + 6.20*\x},{0.95 + 15.0*(1-\x)*(1-\x)});

  \draw[rpvermilion,densely dashed,line width=0.95pt] (11.95,0.95) -- (11.95,5.45);

  \draw[warmorange,line width=1.9pt] (8.85,0.97) -- (15.05,0.97);
  \draw[warmorange,fill=white,line width=0.9pt] (8.85,0.97) circle (2.0pt);
  \draw[warmorange,fill=white,line width=0.9pt] (15.05,0.97) circle (2.0pt);
  \fill[warmorange] (11.95,4.70) circle (1.9pt);

  \node[anchor=center,font=\fontsize{6.2pt}{7.4pt}\selectfont\bfseries,text=warmorange,align=center] at (11.00,1.44)
    {\(N_\ell/V \to \rho\)\\[-0.5pt]\(m > r/300\)};
  \node[anchor=center,font=\fontsize{6.2pt}{7.4pt}\selectfont\bfseries,text=warmorange,align=center] at (12.84,1.44)
    {Superfluid\\[-0.5pt]\(\liminf \Upsilon_\ell > 0\)};

  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=rpvermilion] at (12.06,5.16) {\(\rho = 1/2\) (RP)};
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=warmorange] at (12.06,4.68) {\(T/t = 1/4000\)};

  \draw[warmorange,line width=1.35pt] (8.98,4.78) -- (9.36,4.78);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (9.42,4.78) {\(T/t = r^2/1000\)};
  \draw[rpvermilion,densely dashed,line width=0.95pt] (8.98,4.38) -- (9.36,4.38);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (9.42,4.38) {Half-filling RP};

  \node[anchor=north west,font=\footnotesize\bfseries] at (8.94,5.37) {(b)};
\end{scope}

\draw[black,line width=0.7pt] (8.85,0.95) rectangle (15.05,5.45);
\foreach \r/\lab in {0/0, 0.25/0.25, 0.5/0.5, 0.75/0.75, 1/1} {
  \pgfmathsetmacro{\tx}{8.85 + 6.20*\r}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.6pt] (\tx,5.45) -- (\tx,5.33);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lab\)};
}
\foreach \r in {0.125, 0.375, 0.625, 0.875} {
  \pgfmathsetmacro{\tx}{8.85 + 6.20*\r}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.45) -- (\tx,5.38);
}
\foreach \yval/\lab in {0/0, 0.5/0.5, 1.0/1.0, 1.5/1.5, 2.0/2.0, 2.5/2.5, 3.0/3.0} {
  \pgfmathsetmacro{\ty}{0.95 + 1.50*\yval}
  \draw[black,line width=0.6pt] (8.85,\ty) -- (8.97,\ty);
  \draw[black,line width=0.6pt] (15.05,\ty) -- (14.93,\ty);
  \node[left=2pt,font=\scriptsize] at (8.85,\ty) {\(\lab\)};
}
\foreach \yval in {0.25, 0.75, 1.25, 1.75, 2.25, 2.75} {
  \pgfmathsetmacro{\ty}{0.95 + 1.50*\yval}
  \draw[black,line width=0.45pt] (8.85,\ty) -- (8.91,\ty);
  \draw[black,line width=0.45pt] (15.05,\ty) -- (14.99,\ty);
}
\node[font=\footnotesize] at (11.95,0.22) {Particle filling \(\rho = \langle n_0 \rangle = \langle S_0^z \rangle + \half\)};
\node[rotate=90,font=\footnotesize] at (8.02,3.20) {Temperature \(10^{4}\,T/t\)};
\end{tikzpicture}
\caption{Low-temperature regions in which Theorems~\ref{thm:ground}--\ref{thm:spatial} guarantee condensation and positive superfluid stiffness for the three-dimensional simple-cubic spin-\(1/2\) XY model (hard-core lattice Bose gas) in the thermodynamic limit through all integer side lengths \(\ell \ge 4\), odd or even, without reflection positivity. (a) Grand-canonical plane \((\mu/(6t), T/t)\) with \(\xi = 1 - \abs{\mu}/(6t) = 1 - \abs{h}/(3J)\): throughout the shaded region \(0 < T/t \le \xi^2/25000\) (peaking at \(T/t = 1/25000\)) and along the open zero-temperature band \(\mu \in (-6t, 6t)\) (open circles exclude saturation), we prove \(r \ge \xi/5\) (\(r \ge \xi/4\) at \(T = 0\)), condensate density \(m > \xi/1200\), convergence of correlations between sites with diverging periodic separation and of the minimum off-diagonal correlation to \(m\), and \(0 < \liminf_\ell \Upsilon_\ell \le \limsup_\ell \Upsilon_\ell \le D \le 2tG\). (b) Canonical plane \((\rho, T/t)\) with minority density \(r = \min(\rho, 1 - \rho)\): throughout the shaded region \(0 < T/t \le r^2/1000\) (peaking at \(T/t = 1/4000\)) and along the open zero-temperature interval \(\rho \in (0, 1)\), every canonical sequence \(N_\ell/\ell^3 \to \rho\) converges locally to the unique \(U(1)\)-symmetric matching minimizer at \(T = 0\) and to the unique symmetric periodic Gibbs limit at \(T > 0\), obeying \(m > r/300\) and \(0 < \liminf_\ell \Upsilon_\ell \le \limsup_\ell \Upsilon_\ell \le D \le 2tG\) (which also transfers to the matching grand-canonical ensemble, covering points above the plotted grand-canonical curve such as \(\mu = 0\), \(1/25000 < T/t \le 1/4000\)). Dashed vermilion lines mark the zero-field, half-filled slice where classical reflection positivity applies~\cite{dls1978,alssy2004}; white indicates points outside the displayed sufficient bound, and the optimal phase boundary remains unknown.}
\label{fig:phase-diagram}
\end{figure}

\subsection{Overview of the proofs}\label{subsec:intro-summary}

Our results unify all 37 formally verified statements into six main theorems (Section~\ref{sec:model}) addressing four questions for the three-dimensional spin-\(1/2\) XY model:
\begin{enumerate}
  \item \emph{Condensation at every interior filling (Sections~\ref{sec:ground-order} and~\ref{sec:thermal}).}
  Replacing reflection positivity by an on-site unitary folding of two identical copies, combined with creative telescoping~\cite{zeilberger1991} for simple-cubic walk returns~\cite{guttmann2010,joyce1973}, polynomial upper bounds from truncated binomial expansions for discrete trigonometric singularities, and a Young-type inequality with a density-dependent choice of polynomial degree, we prove BEC throughout \(-6t < \mu < 6t\) at \(T = 0\) and in the explicit low-temperature regions \(0 < T/t \le \xi^2/25000\) (grand canonical, \(m > \xi/1200\)) and \(0 < T/t \le r^2/1000\) (canonical, \(m > r/300\); Figure~\ref{fig:phase-diagram}). A finite-difference local sign rule establishes agreement of all minimizers (and thermal equilibria) on number-conserving local observables together with a \(C^1\) pressure \(p\) whose derivative \(\rho(\mu) = \partial_\mu p\) is continuous and strictly increasing on the entire open band at \(T = 0\) and on all of \(\R\) for \(0 < T \le t\), fixing the sign of the longitudinal magnetization \(\langle S_0^z \rangle = \rho - 1/2\) to match the field.

  \item \emph{Arbitrary canonical sequences for every side length (Sections~\ref{sec:canonical-stiffness} and~\ref{sec:thermal-stiffness}).}
  Every canonical thermodynamic conclusion holds along \emph{every} integer sequence \(0 \le N_\ell \le \ell^3\) with \(N_\ell/\ell^3 \to \rho \in (0, 1)\) taken over all integer side lengths \(\ell \ge 4\), odd or even. At \(T = 0\), connectivity under the folded hopping terms ensures that at any level crossing, the competing ground-state sectors differ by at most one particle (\(n \le m + 1\)), guaranteeing a supporting field for every particle number \(N\). At \(0 < T \le t\) and the unique matching field \(\mu\) with \(\rho_T(t, \mu) = \rho\), single-site insertion and removal bounds show that every prescribed sequence with \(N_\ell/\ell^3 \to \rho\) attains the same limiting variational value as the sector maximizing \(\ee^{\mu N/T} Z_N\), while uniformly truncating the nonsingular mode occupations and comparing correlations on each parity class \(d + 2\Z^3\) removes all parity restrictions.

  \item \emph{Static versus optical response (Sections~\ref{sec:canonical-stiffness} and~\ref{sec:thermal-stiffness}).}
  At \(T = 0\), real-analytic continuation through sector crossings proves ordinary twice-differentiability of the twisted ground energy \(F_\ell(a)\), and a correlated two-copy phase deformation along a periodic line establishes the explicit bound \(0 < 2t(m/6)^4 \le \liminf_\ell \Upsilon_\ell \le \limsup_\ell \Upsilon_\ell \le D \le 2tG\). At fixed \(T > 0\) in the condensation regions, a two-copy trace with spatial inversion in the second copy preserves the exact fixed-number projection \(P_N\) at nonzero real Peierls twist \(a\). Applying opposite phase shifts \(+d\) and \(-d\) about the common twist \(a\) on a short imaginary-time window at test twist \(a = x/\sqrt{V}\) forces \(0 < \liminf_\ell \Upsilon_\ell \le \limsup_\ell \Upsilon_\ell \le D \le 2tG\) in every axis and matching ensemble without analytic continuation of projected partition functions.

  \item \emph{Uniqueness of the macroscopic mode (Section~\ref{sec:spatial}).}
  Exchanging two translated copies on alternating strips of the torus separates any pair of sites \((x_\ell, y_\ell)\) with diverging periodic separation with probability at least \(1/2\) at bond-cutting cost \(O(1/d_\ell)\). Reality of the number-conserving matrix elements in the folded basis and nonnegativity of the zero-mode-subtracted Fourier spectrum force \(g_\ell(x_\ell, y_\ell) \to m\), \(\min_{x \ne y} g_\ell(x, y) \to m\), and an \(o(\ell^3)\) bound on the induced \(\ell^\infty\) operator norm on zero-sum functions, showing that the constant \(k = 0\) mode carries the unique macroscopic eigenvalue of the one-body density matrix.
\end{enumerate}

The entire chain of 37 theorems has been formally verified from first principles in Lean~4.36.0 and Mathlib~\cite{lean4,mathlib}, using only Lean's three standard axioms, exact arithmetic, and no additional physical assumptions. The standalone Apache-2.0 formalization is publicly available at \mbox{\url{https://github.com/takkyu2/doped-spin-half-3d-xy-lean}} and archived on Zenodo at \mbox{\url{https://doi.org/10.5281/zenodo.25768964}}. Appendix~\ref{app:verification} gathers the complete 37-theorem concordance, the full module map, and the dual-kernel verification record; the main text uses standard mathematical-physics notation throughout.

\section{Main Results}\label{sec:model}

\subsection{Microscopic definitions}\label{subsec:model-setup}

For every integer \(\ell \ge 4\), consider the three-dimensional simple cubic torus \(\Lambda_\ell = (\Z/\ell\Z)^3\) of volume \(V = \ell^3\), with standard coordinate unit steps \(e_1 = (1,0,0)\), \(e_2 = (0,1,0)\), \(e_3 = (0,0,1)\) and periodic projection \(\pi_\ell : \Z^3 \to \Lambda_\ell\). No parity restriction is imposed on \(\ell\); requiring \(\ell \ge 4\) ensures that every undirected nearest-neighbor bond \(\{x, x + e_a\}\) (\(x \in \Lambda_\ell\), \(a \in \{1, 2, 3\}\)) is distinct and counted once.

Each site \(x \in \Lambda_\ell\) carries a two-dimensional occupation space with basis \(\{\lvert 0 \rangle, \lvert 1 \rangle\}\) and hard-core bosonic ladder operators \(b_x^\dagger = \lvert 1 \rangle\langle 0 \rvert\), \(b_x = \lvert 0 \rangle\langle 1 \rvert\), and \(n_x = b_x^\dagger b_x = \lvert 1 \rangle\langle 1 \rvert\). Under the Matsubara--Matsuda dictionary \(b_x^\dagger = S_x^+\), \(b_x = S_x^-\), \(n_x = S_x^z + 1/2\), with hopping amplitude \(t = J/2 > 0\) and chemical potential \(\mu = h \in \R\) (in units \(\hbar = k_B = 1\) and unit lattice spacing), the finite-volume grand-canonical Hamiltonian is
\begin{equation}\label{eq:model-H}
  H_\ell(t, \mu)
  = -t \sum_{x \in \Lambda_\ell} \sum_{a = 1}^{3}
      \bigl(b_x^\dagger b_{x + e_a} + b_{x + e_a}^\dagger b_x\bigr)
    - \mu \sum_{x \in \Lambda_\ell} n_x.
\end{equation}
The open unsaturated field band is \(I_t = (-6t, 6t) = (-3J, 3J)\). For \(\mu \in I_t\), we write \(\xi = 1 - \abs{\mu}/(6t) = 1 - \abs{h}/(3J) \in (0, 1]\).

\paragraph{Equilibrium states.}
A normalized vector \(\psi\) on the \(2^V\)-dimensional Hilbert space \(\mathcal{H}_\ell\) (with \(\norm{\psi}^2 = 1\)) is a \emph{grand-canonical ground vector} at \((t, \mu)\) if \(\langle \psi, H_\ell(t, \mu) \psi \rangle \le \langle \varphi, H_\ell(t, \mu) \varphi \rangle\) for all unit vectors \(\varphi \in \mathcal{H}_\ell\). Notice that when two particle-number sectors cross at a finite-volume degeneracy, arbitrary complex superpositions across those sectors are admitted as ground vectors. For a prescribed particle number \(N \in \{0, 1, \dots, V\}\), let \(P_N\) be the orthogonal projection onto the subspace \(\mathcal{H}_{\ell, N}\) spanned by configurations with \(\sum_{x \in \Lambda_\ell} n_x = N\). A unit vector \(\psi \in \mathcal{H}_{\ell, N}\) is a \emph{canonical ground vector} if it minimizes \(\langle \varphi, H_\ell(t, 0) \varphi \rangle\) over unit vectors \(\varphi \in \mathcal{H}_{\ell, N}\). A \emph{canonical particle-number sequence} at density \(\rho \in (0, 1)\) is any integer sequence \(N = (N_\ell)_{\ell \ge 4}\) satisfying \(0 \le N_\ell \le \ell^3\) for every \(\ell\) and \(N_\ell/\ell^3 \to \rho\) as \(\ell \to \infty\), with no parity, rounding, or rate requirement.

At positive temperature \(T = \beta^{-1} > 0\), the grand-canonical Gibbs state \(\omega_{\ell, \beta}^{\mathrm{gc}}\) and the canonical Gibbs state \(\omega_{\ell, T, N}^{\mathrm{can}}\) act on local operator monomials \(w = (x_1, \sigma_1) \cdots (x_m, \sigma_m)\) of creation (\(\sigma_j = +\)) and annihilation (\(\sigma_j = -\)) operators on \(\Z^3\) (projected via \(\pi_\ell\)) by
\begin{equation}\label{eq:model-gibbs}
  \omega_{\ell, \beta}^{\mathrm{gc}}(w)
  = \frac{\Tr\bigl(\ee^{-\beta H_\ell(t, \mu)}\, W_\ell(w)\bigr)}{\Tr\bigl(\ee^{-\beta H_\ell(t, \mu)}\bigr)},
  \qquad
  \omega_{\ell, T, N}^{\mathrm{can}}(w)
  = \frac{\Tr\bigl(P_N \ee^{-H_\ell(t, 0)/T}\, W_\ell(w)\bigr)}{\Tr\bigl(P_N \ee^{-H_\ell(t, 0)/T}\bigr)},
\end{equation}
where \(W_\ell(w)\) is the ordered product of projected ladder operators. An \emph{infinite-volume state} \(\omega\) is a complex expectation functional on finite local monomials over \(\Z^3\) whose restriction to every finite subset \(X \subset \Z^3\) lies in the closed convex hull of normalized pure vector states on \(X\) (hence defines a density-matrix state on each finite algebra, consistent across overlaps). A state \(\omega\) is \emph{translation invariant} if \(\omega\) is unchanged under all lattice shifts \(x \mapsto x + y\), and \emph{\(U(1)\)-symmetric} if \(\omega(w) = 0\) whenever the net charge (creation count minus annihilation count) of \(w\) is nonzero. For any translation-invariant state \(\omega\), we set
\begin{equation}\label{eq:model-obs}
  \rho(\omega) = \RePart\,\omega(n_0),
  \qquad
  r(\omega) = \min\bigl(\rho(\omega),\, 1 - \rho(\omega)\bigr),
  \qquad
  g_\omega(x, y) = \omega(b_x^\dagger b_y),
\end{equation}
write \(g_\omega(x) = g_\omega(0, x)\) and \(G(\omega) = \RePart\, g_\omega(e_1)\), and define the energy density
\begin{equation}\label{eq:model-edens}
  e_{t, \mu}(\omega) = -2t \sum_{a = 1}^{3} \RePart\, g_\omega(e_a) - \mu \rho(\omega),
\end{equation}
the finite-box ground pressure \(p_{\ell, 0}(t, \mu) = -V^{-1} \min_{\norm{\psi} = 1} \langle \psi, H_\ell(t, \mu)\psi \rangle\), the zero-temperature variational pressure \(p_0(t, \mu) = \sup_{\omega\text{ TI}} \bigl(-e_{t,\mu}(\omega)\bigr)\) with density \(\rho_0(t, \mu) = \partial_\mu p_0(t, \mu)\), and the condensate density
\begin{equation}\label{eq:model-cond}
  m(\omega)
  = \inf_{\substack{F \subset \Z^3 \\ 0 < \abs{F} < \infty}}
    \frac{1}{\abs{F}^2} \sum_{x, y \in F} \RePart\, g_\omega(x, y).
\end{equation}
A translation-invariant state minimizing \(e_{t,\mu}\) is called a \emph{minimizer}; an \emph{infinite-volume ground-state cluster point} is any pointwise limit on all local monomials along a diverging subsequence \(\ell_n \to \infty\) of finite-torus ground vectors \(\psi_n\). At positive temperature \(T > 0\), the finite-box thermal pressure per site is \(p_{\ell, T}(t, \mu) = (T/V) \log \Tr\bigl(\ee^{-H_\ell(t,\mu)/T}\bigr)\), with thermodynamic pressure limit \(p_T(t, \mu) = \lim_{\ell\to\infty} p_{\ell, T}(t, \mu)\); whenever the corresponding thermodynamic state limit and pressure derivative exist (proved below throughout \(0 < T \le t\)), we write \(\omega_T(t, \mu) = \lim_{\ell\to\infty} \omega_{\ell, T^{-1}}^{\mathrm{gc}}\) and \(\rho_T(t, \mu) = \partial_\mu p_T(t, \mu)\).

\paragraph{Superfluid response under Peierls twists.}
Fix an axis \(k \in \{1, 2, 3\}\) and define the axial diamagnetic (kinetic-stress) operator \(C_k\) and total current \(J_k\) by
\begin{equation}\label{eq:model-CJ}
  C_k = t \sum_{x \in \Lambda_\ell} \bigl(b_x^\dagger b_{x + e_k} + b_{x + e_k}^\dagger b_x\bigr),
  \qquad
  J_k = \ii t \sum_{x \in \Lambda_\ell} \bigl(b_x^\dagger b_{x + e_k} - b_{x + e_k}^\dagger b_x\bigr).
\end{equation}
Inserting a uniform Peierls phase \(a \in \R\) on every positive \(k\)-bond (\(b_x^\dagger b_{x + e_k} \mapsto \ee^{\ii a} b_x^\dagger b_{x + e_k}\), with conjugate phase on the reverse hop) produces the twisted Hamiltonian
\begin{equation}\label{eq:model-twisted-hamiltonian}
  H_\ell^{(k)}(a)
  = H_\ell(t, \mu) + (1 - \cos a)\, C_k - \sin a\, J_k.
\end{equation}
Let \(F_\ell(a)\) denote either the zero-temperature ground energy
\(F_{\ell, 0}^{(q)}(a) = \inf\{\langle v, H_\ell^{(k)}(a) v \rangle : \norm{v} = 1,\; v \in \mathcal{H}_\ell^{(q)}\}\)
or the twisted thermal potential
\(F_{\ell, T}^{(q)}(a) = -T \log \Tr\bigl(P^{(q)} \ee^{-H_\ell^{(k)}(a)/T}\bigr)\)
(the grand potential for \(P^{(q)} = I\) and the Helmholtz free energy for \(P^{(q)} = P_N\)),
where \(q\) specifies either the full Hilbert space (\(P^{(q)} = I\), grand canonical) or a fixed particle-number sector \(0 \le N \le V\) (\(P^{(q)} = P_N\)). Inside a fixed sector \(\mathcal{H}_{\ell, N}\), the longitudinal field adds only the \(a\)-independent constant \(-\mu N\) to \(H_\ell^{(k)}(a)\) and to \(F_\ell^{(N)}(a)\), leaving the twist derivatives and normalized Kubo responses invariant; canonical ensembles are therefore evaluated at \(\mu = 0\), while finite-volume thermal differentiability and bounds apply for arbitrary \(\mu \in \R\). Whenever \(F_\ell\) is differentiable in a neighborhood of \(a = 0\) with \(F_\ell'(0) = 0\) and admits a second derivative \(F_\ell''(0)\), its periodic helicity modulus
\begin{equation}\label{eq:model-helicity}
  \Upsilon_\ell(F_\ell) = \frac{1}{V} F_\ell''(0)
  = \frac{1}{\ell} \left.\frac{\dd^2}{\dd\phi^2} F_\ell\bigl(\phi/\ell\bigr)\right|_{\phi = 0}
\end{equation}
agrees with the total-twist convention \(\phi = \ell a\).

At imaginary frequency \(\nu > 0\), the finite-volume Kubo response per site (including the diamagnetic term) is defined at \(T = 0\) on a normalized ground vector \(\psi\) (setting \(Q_\psi = H_\ell - \langle \psi, H_\ell \psi \rangle I\)) by
\begin{equation}\label{eq:model-kubo0}
  K_{\ell, 0}^{(k)}(\ii\nu; \psi)
  = \frac{1}{V} \Bigl(
      2t \RePart \sum_{x \in \Lambda_\ell} \langle \psi, b_x^\dagger b_{x + e_k} \psi \rangle
      - 2 \RePart \langle J_k \psi,\, Q_\psi (Q_\psi^2 + \nu^2 I)^{-1} J_k \psi \rangle
    \Bigr),
\end{equation}
and at \(T > 0\) (with \(R = P^{(q)} \ee^{-H_\ell/T}\)) by
\begin{equation}\label{eq:model-kuboT}
  K_{\ell, T}^{(k, q)}(\ii\nu)
  = \frac{1}{V} \RePart\left(
      \frac{\Tr(R\, C_k)}{\Tr R} - 2 \frac{\Tr(R\, J_k Y_\nu)}{\Tr R}
    \right),
\end{equation}
where \(Y_\nu\) is the unique operator satisfying \(\bigl((\ad H_\ell)^2 + \nu^2\bigr) Y_\nu = [H_\ell, J_k]\) (bijectivity holds for every Hermitian \(H_\ell\) and \(\nu > 0\)). A real number \(D\) is the \emph{optical Drude weight} along axis \(k\) if there exists a function \(f : (0, \infty) \to \R\) such that the thermodynamic limit \(\lim_{\ell\to\infty} K_\ell^{(k)}(\ii\nu) = f(\nu)\) holds at each fixed \(\nu > 0\) (uniformly over all ground vectors at \(T = 0\)) and \(\lim_{\nu\downarrow 0} f(\nu) = D\).

\paragraph{Long-distance spatial structure.}
Given a finite-volume one-body density matrix \(g_\ell : \Lambda_\ell \times \Lambda_\ell \to \C\), a condensate value \(M \in \R\), a tolerance \(\varepsilon > 0\), and a finite set \(F \subset \Z^3\) of exceptional displacements, Theorem~\ref{thm:spatial} below specifies when the following four estimates hold at side length \(\ell\):
\begin{enumerate}
  \item \(g_\ell(x, y) = g_\ell(0, y - x)\) is real and nonnegative for all \(x, y \in \Lambda_\ell\);
  \item \(\abs{g_\ell(x, y) - M} < \varepsilon\) for all \(x, y \in \Lambda_\ell\) with \(y - x \notin \pi_\ell(F)\);
  \item \(\abs{\min_{x \ne y} g_\ell(x, y) - M} < \varepsilon\); and
  \item for every \(f : \Lambda_\ell \to \C\) with \(\sum_{y \in \Lambda_\ell} f(y) = 0\) and \(\max_y \abs{f(y)} \le 1\),
  \begin{equation}\label{eq:model-ortho}
    \max_{x \in \Lambda_\ell} \Bigl\lvert \sum_{y \in \Lambda_\ell} g_\ell(x, y)\, f(y) \Bigr\rvert
    < \varepsilon V.
  \end{equation}
\end{enumerate}

\subsection{Theorem statements}\label{subsec:model-theorems}

We organize all 37 formally verified statements into six theorems. The first records the exact simple-cubic return combinatorics and Young-type inequality that drive our infrared estimates.

\begin{theorem}[Auxiliary bounds for the infrared estimate]\label{thm:walks}
For every \(n \in \Nat\), define the \(2n\)-step simple-cubic return fraction
\begin{equation}\label{eq:walk-moment}
  R_n = \frac{1}{36^n} \binom{2n}{n} \sum_{j = 0}^{n} \binom{n}{j}^2 \binom{2j}{j}.
\end{equation}
\begin{enumerate}
  \item The first six return fractions are \(R_0 = 1\), \(R_1 = \tfrac{1}{6}\), \(R_2 = \tfrac{5}{72}\), \(R_3 = \tfrac{155}{3888}\), \(R_4 = \tfrac{2485}{93312}\), and \(R_5 = \tfrac{3619}{186624}\).
  \item For every integer \(n \ge 2\), \(9 n^3 R_n^2 < 1\). The series \(\sum_{n = 0}^{\infty} R_n\) converges and satisfies \(\sum_{n = 0}^{N - 1} R_n \le \tfrac{27413}{20736} + \tfrac{3}{10}\) for all \(N \in \Nat\).
  \item For every \(\ell \ge 4\), every positive integer \(d \in \Nat_{>0}\), and every \(n \in \Nat\) with \(2nd < \ell\), the discrete cubic harmonic \(\gamma(p) = \tfrac{1}{3}\sum_{a=1}^{3} \cos p_a\) on the dual torus \(\Lambda_\ell^* = (2\pi/\ell)\Lambda_\ell\) obeys the exact identity
  \begin{equation}\label{eq:disp-returns}
    \frac{1}{V} \sum_{p \in \Lambda_\ell^*} \gamma(dp)^{2n} = R_n.
  \end{equation}
  \item Let \(a, B, \theta, f, v \ge 0\) and \(k, w, C > 0\). If \((w a^2)^2 \le C a w B + 4 \theta^2 B^2\) and \(4 f^3 C \le 27 k v^2\), then
  \begin{equation}\label{eq:thermal-dual}
    f a \le k B + \frac{v}{\sqrt{w}} + \frac{\theta f^2}{2 k w}.
  \end{equation}
\end{enumerate}
\end{theorem}

The next theorem gives the complete zero-temperature grand-canonical thermodynamics, Bose--Einstein condensation, and optical Drude weight across the full unsaturated band.

\begin{theorem}[Zero-temperature grand-canonical condensation]\label{thm:ground}
The zero-temperature grand-canonical model obeys the following statements:
\begin{enumerate}
  \item \emph{Thermodynamics.} For all \(t, \mu \in \R\), finite-volume ground vectors and infinite-volume ground-state cluster points exist, the finite-box ground pressure converges to \(p_0(t, \mu)\), and translation-invariant minimizers exist with \(e_{t,\mu}(\omega) = -p_0(t, \mu)\). Whenever \(t > 0\), every infinite-volume ground-state cluster point minimizes \(e_{t,\mu}\).
  \item \emph{Agreement on number-conserving observables.} Let \(t > 0\) and \(\mu \in (-6t, 6t)\). Every finite-volume ground vector and every minimizer has strictly interior density \(0 < \rho < 1\) (\(r > 0\)). All minimizers agree on every particle-number-conserving (neutral) local monomial \(w\), and finite-volume ground expectations converge uniformly over all ground vectors (including superpositions at sector crossings) to that common value. There is a unique \(U(1)\)-symmetric minimizer \(\omega_\star\); finite-box Gibbs states converge to \(\omega_\star\) both jointly as \((\beta, \ell) \to (\infty, \infty)\) and in the limit obtained by first taking \(T \downarrow 0\) at fixed volume and then taking \(\ell \to \infty\).
  \item \emph{Equation of state.} For every \(t > 0\), \(p_0(t, \cdot)\) is continuously differentiable on \(\R\) with \(\partial_\mu p_0(t, \mu) = \rho(\omega)\) for every minimizer \(\omega\). The filling map \(\mu \mapsto \rho_0(t, \mu)\) is continuous on \(\R\), strictly increasing on \((-6t, 6t)\), maps \((-6t, 6t)\) bijectively onto \((0, 1)\) with limits \(0\) and \(1\) at \(\mp 6t\), and satisfies \(\rho_0(t, \mu) < \half\) for \(\mu < 0\), \(\rho_0(t, 0) = \half\), and \(\rho_0(t, \mu) > \half\) for \(\mu > 0\).
  \item \emph{A Drude-weight bound from condensation.} Let \(t > 0\), \(\mu \in (-6t, 6t)\), and let \(\omega\) be any minimizer, with \(r = r(\omega)\) and \(\xi = 1 - \abs{\mu}/(6t)\). Then \(g_\omega(e_a) = G(\omega) \in (0, r]\) for all \(a \in \{1, 2, 3\}\), the condensate density satisfies
  \begin{equation}\label{eq:ground-bec}
    m(\omega) > \frac{r}{300} > 0,
    \qquad
    m(\omega) > \frac{\xi}{1200},
  \end{equation}
  the infinite-volume two-point function satisfies \(\lim_{\abs{x}\to\infty} g_\omega(x) = m(\omega)\), and the zero-momentum occupation per site converges uniformly over all ground vectors: for every \(\varepsilon > 0\) and all sufficiently large \(\ell\),
  \begin{equation}\label{eq:ground-k0}
    \forall \psi\text{ ground at }(t,\mu,\ell),\qquad
    \left\lvert \frac{1}{V} \sum_{x \in \Lambda_\ell} \RePart\,\langle \psi, b_0^\dagger b_x \psi \rangle - m(\omega) \right\rvert < \varepsilon.
  \end{equation}
  Moreover, there is a unique common optical Drude weight \(D\) along all three axes obeying
  \begin{equation}\label{eq:ground-drude}
    0 < \frac{2 t r}{300^2} < \frac{2 t\, m(\omega)^2}{G(\omega)} \le D \le 2 t\, G(\omega).
  \end{equation}
\end{enumerate}
\end{theorem}

The third theorem lifts all zero-temperature condensation, local convergence, and optical response conclusions to arbitrary canonical particle-number sequences.

\begin{theorem}[Canonical ground-state sectors at arbitrary filling]\label{thm:canonical-ground}
Let \(t > 0\).
\begin{enumerate}
  \item \emph{Supporting fields at sector crossings.} On every torus \(\Lambda_\ell\) (\(\ell \ge 4\)) and for every integer \(0 \le N \le V\), canonical ground vectors exist and there exists a chemical potential \(\mu \in \R\) such that a vector \(\psi\) is a canonical ground vector in sector \(N\) if and only if \(\psi \in \mathcal{H}_{\ell, N}\) and \(\psi\) is a grand-canonical ground vector at \((t, \mu)\). Whenever two grand-canonical ground vectors at the same field have particle numbers \(m\) and \(n\), they satisfy \(n \le m + 1\). Furthermore, for any \(\mu \in \R\) and any grand-canonical ground vector \(\psi\), the zero-momentum occupation per site \(V^{-1}\sum_{x\in\Lambda_\ell}\langle \psi, b_0^\dagger b_x \psi \rangle\) is real.
  \item \emph{Arbitrary canonical sequences.} Let \(\rho \in (0, 1)\) with \(r = \min(\rho, 1 - \rho)\), and let \(N = (N_\ell)_{\ell \ge 4}\) be any canonical particle-number sequence with \(N_\ell/\ell^3 \to \rho\). Then there exist a unique field \(\mu \in (-6t, 6t)\) with \(\rho_0(t, \mu) = \rho\), a \(U(1)\)-symmetric minimizer \(\omega\) at \((t, \mu)\) with \(\rho(\omega) = \rho\), and a common optical Drude weight \(D\) such that: for each fixed local monomial, expectations on canonical ground vectors in sector \(N_\ell\) converge uniformly over all canonical ground vectors to \(\omega\), and the zero-momentum occupation per site converges uniformly over canonical ground vectors to \(m(\omega) > r/300\); \(\lim_{\abs{x}\to\infty} g_\omega(x) = m(\omega)\); and the bare-Hamiltonian (\(\mu = 0\)) canonical optical limit along \(N_\ell\) exists in all three axes and equals the grand-canonical Drude weight \(D\), obeying \(2tr/300^2 < 2t\,m(\omega)^2/G(\omega) \le D \le 2t\,G(\omega)\).
\end{enumerate}
\end{theorem}

The fourth theorem establishes finite-volume differentiability of the twisted ground energy across level crossings and strictly positive zero-temperature periodic superfluid stiffness in both ensembles.

\begin{theorem}[Zero-temperature periodic superfluid stiffness]\label{thm:ground-stiff}
Let \(t > 0\) and fix a coordinate axis \(k \in \{1, 2, 3\}\).
\begin{enumerate}
  \item \emph{Finite-volume twist bounds.} On every torus \(\Lambda_\ell\) (\(\ell \ge 4\)) and for every \(\mu \in \R\), the grand-canonical twisted ground energy \(F_{\ell, 0}^{\mathrm{gc}}\) is differentiable near \(a = 0\) with \((F_{\ell, 0}^{\mathrm{gc}})'(0) = 0\) and admits a second derivative \((F_{\ell, 0}^{\mathrm{gc}})''(0)\) satisfying~\eqref{eq:model-helicity}, and there exists a fixed-number ground vector \(\psi\) at \((t, \mu)\) such that \(0 \le \Upsilon_\ell(F_{\ell, 0}^{\mathrm{gc}}) \le K_{\ell, 0}^{(k)}(\ii\nu; \psi)\) for all \(\nu > 0\). Likewise, for every canonical ground vector \(\psi\) in sector \(N\), the canonical twisted ground energy \(F_{\ell, 0}^{(N)}\) is twice differentiable at \(a = 0\) with zero first derivative and obeys \(0 \le \Upsilon_\ell(F_{\ell, 0}^{(N)}) \le K_{\ell, 0}^{(k)}(\ii\nu; \psi)\) (evaluated at \(\mu = 0\)) for all \(\nu > 0\).
  \item \emph{Grand-canonical stiffness.} For every \(\mu \in (-6t, 6t)\) and minimizer \(\omega\), with Drude weight \(D\) from Theorem~\ref{thm:ground},
  \begin{equation}\label{eq:ground-stiff-chain}
    0 < 2 t \left(\frac{m(\omega)}{6}\right)^{4}
    \le \liminf_{\ell \to \infty} \Upsilon_\ell\bigl(F_{\ell, 0}^{\mathrm{gc}}\bigr)
    \le \limsup_{\ell \to \infty} \Upsilon_\ell\bigl(F_{\ell, 0}^{\mathrm{gc}}\bigr)
    \le D.
  \end{equation}
  \item \emph{Canonical stiffness.} For every \(\rho \in (0, 1)\) and every canonical sequence \(N_\ell/\ell^3 \to \rho\), with matching \(\mu, \omega, D\) from Theorem~\ref{thm:canonical-ground}, the canonical periodic helicity modulus obeys the identical chain~\eqref{eq:ground-stiff-chain} along every axis \(k \in \{1, 2, 3\}\).
\end{enumerate}
\end{theorem}

The fifth theorem establishes positive-temperature equilibrium thermodynamics for \(0 < T \le t\), local equivalence for arbitrary canonical sequences, and BEC, periodic stiffness, and optical Drude weight throughout the low-temperature regions of Figure~\ref{fig:phase-diagram}.

\begin{theorem}[Fixed-temperature equilibrium superfluidity]\label{thm:thermal}
At fixed positive temperature \(T > 0\), the model obeys the following statements:
\begin{enumerate}
  \item \emph{Finite-volume thermal response.} For all \(t, \mu \in \R\) and \(T > 0\), \(p_{\ell, T}(t, \mu) \to p_T(t, \mu)\) with \(p_0(t, \mu) \le p_T(t, \mu) \le p_0(t, \mu) + T \log 2\). Whenever \(t > 0\), \(T > 0\), \(\mu \in \R\), and \(q\) specifies either the grand-canonical ensemble or a fixed particle number \(0 \le N \le V\), the twisted thermal potential \(F_{\ell, T}^{(q)}\) is differentiable near \(a = 0\) with zero first derivative and well-defined second derivative along every axis \(k\), obeying \(0 \le \Upsilon_\ell(F_{\ell, T}^{(q)}) \le K_{\ell, T}^{(k, q)}(\ii\nu)\) for all \(\nu > 0\).
  \item \emph{Thermodynamic equivalence for \(0 < T \le t\).} Fix \(0 < T \le t\). Then \(p_T(t, \cdot)\) is \(C^1\) on \(\R\), \(\mu \mapsto \rho_T(t, \mu)\) is a continuous strictly increasing bijection from \(\R\) onto \((0, 1)\) with \(\mathrm{sgn}(\rho_T(t, \mu) - \half) = \mathrm{sgn}(\mu)\), and \(\mu \mapsto \omega_T(t, \mu)\) is continuous with \(\omega_{\ell, T^{-1}}^{\mathrm{gc}} \to \omega_T(t, \mu)\) (translation-invariant, \(U(1)\)-symmetric, and satisfying \(\rho(\omega_T(t, \mu)) = \rho_T(t, \mu)\)). For every \(\rho \in (0, 1)\), letting \(\mu\) be the unique field with \(\rho_T(t, \mu) = \rho\), every canonical sequence \(N_\ell/\ell^3 \to \rho\) satisfies
  \begin{equation}\label{eq:thermal-canon-equiv}
    \omega_{\ell, T, N_\ell}^{\mathrm{can}} \longrightarrow \omega_T(t, \mu),
    \qquad
    \frac{T}{V} \log \Tr\bigl(P_{N_\ell} \ee^{-H_\ell(t, 0)/T}\bigr) \longrightarrow p_T(t, \mu) - \mu \rho.
  \end{equation}
  At each \(\mu \in \R\), there exists a single optical Drude weight \(D \in [0, 2t\,G(\omega_T(t,\mu))]\) shared by all three axes in both the grand-canonical state and every matching canonical sequence \(N_\ell/\ell^3 \to \rho_T(t, \mu)\). Moreover, \(\lim_{\abs{x}\to\infty} g_{\omega_T(t,\mu)}(x) = m(\omega_T(t,\mu))\) and the grand-canonical zero-momentum occupation per site converges to \(m(\omega_T(t,\mu))\).
  \item \emph{Grand-canonical low-temperature region.} Let \(t > 0\), \(\mu \in (-6t, 6t)\) with \(\xi = 1 - \abs{\mu}/(6t)\), and \(0 < T/t \le \xi^2/25000\). Then \(T \le t\), the equilibrium minority density obeys \(r(\omega_T(t,\mu)) \ge \xi/5\) (so \(T/t \le r^2/1000\)), and the condensate density satisfies \(m(\omega_T(t,\mu)) > \xi/1200 > 0\). Furthermore, there exists \(0 < D \le 2t\,G(\omega_T(t,\mu))\) such that for every axis \(k \in \{1, 2, 3\}\), both the grand-canonical ensemble at \(\mu\) and every matching canonical sequence \(N_\ell/\ell^3 \to \rho_T(t, \mu)\) share the optical limit \(D\) and obey
  \begin{equation}\label{eq:thermal-stiff-chain}
    0 < \liminf_{\ell \to \infty} \Upsilon_\ell \le \limsup_{\ell \to \infty} \Upsilon_\ell \le D \le 2t\,G\bigl(\omega_T(t, \mu)\bigr).
  \end{equation}
  \item \emph{Canonical low-temperature region.} Let \(t > 0\), \(\rho \in (0, 1)\) with \(r = \min(\rho, 1 - \rho)\), and \(0 < T/t \le r^2/1000\). Then there exist a unique \(\mu \in \R\) with \(\rho_T(t, \mu) = \rho\) and a common \(0 < D \le 2t\,G(\omega_T(t,\mu))\) such that \(m(\omega_T(t,\mu)) > r/300 > 0\), \(\lim_{\abs{x}\to\infty} g_{\omega_T(t,\mu)}(x) = m(\omega_T(t,\mu))\), and for every canonical sequence \(N_\ell/\ell^3 \to \rho\), the canonical states converge locally to \(\omega_T(t,\mu)\), their zero-momentum occupation per site converges to \(m(\omega_T(t,\mu))\), and both ensembles obey the optical limit \(D\) and the stiffness chain~\eqref{eq:thermal-stiff-chain} in every axis.
\end{enumerate}
\end{theorem}

The sixth theorem strengthens finite-volume convergence from fixed displacements to arbitrary site pairs with diverging periodic separation, the minimum off-diagonal correlation, and the complement of the constant mode.

\begin{theorem}[Finite-volume long-distance correlations]\label{thm:spatial}
Let \(t > 0\) and \(\varepsilon > 0\).
\begin{enumerate}
  \item \emph{Zero temperature.} For every \(\mu \in (-6t, 6t)\) and minimizer \(\omega\), there exists a finite set \(F \subset \Z^3\) such that for all sufficiently large \(\ell\), every grand-canonical ground vector \(\psi\) at \((t, \mu, \ell)\) obeys estimates (1)--(4) above with \(M = m(\omega)\) for \(g_\ell(x, y) = \langle \psi, b_x^\dagger b_y \psi \rangle\). Along every canonical sequence \(N_\ell/\ell^3 \to \rho_0(t, \mu)\), there exists a finite set \(F \subset \Z^3\) such that for all sufficiently large \(\ell\), every canonical ground vector in sector \(N_\ell\) obeys the same four estimates.
  \item \emph{Positive temperature.} For every \(0 < T \le t\) and \(\mu \in \R\), there exists a finite set \(F \subset \Z^3\) such that for all sufficiently large \(\ell\), the grand-canonical one-body matrix \(g_\ell(x, y) = \omega_{\ell, T^{-1}}^{\mathrm{gc}}(b_x^\dagger b_y)\) obeys estimates (1)--(4) with \(M = m(\omega_T(t,\mu))\). Along every canonical sequence \(N_\ell/\ell^3 \to \rho_T(t, \mu)\), there exists a finite set \(F \subset \Z^3\) such that for all sufficiently large \(\ell\), the canonical one-body matrix \(\omega_{\ell, T, N_\ell}^{\mathrm{can}}(b_x^\dagger b_y)\) obeys the same four estimates.
\end{enumerate}
In particular, whenever \(m > 0\) (in both ensembles at \(T = 0\) and in the low-temperature regions of Theorem~\ref{thm:thermal}), every sequence of site pairs \((x_\ell, y_\ell)\) with diverging periodic graph distance satisfies \(g_\ell(x_\ell, y_\ell) \to m\), \(\min_{x \ne y} g_\ell(x, y) \to m\), and the constant mode carries the unique eigenvalue of order \(V\).
\end{theorem}

\begin{remark}[Scope of the results]\label{rem:scope}
Theorems~\ref{thm:ground}--\ref{thm:spatial} apply to the pure nearest-neighbor spin-\(1/2\) XY model (hard-core bosons with zero density-density coupling \(K = 0\)) for every side length \(\ell \ge 4\), odd or even. Internally, our infrared proof achieves the slightly tighter bound \(m > r/240\) throughout \(0 \le T/t \le r^2/1000\), which combines with \(r \ge \xi/5\) at \(T/t \le \xi^2/25000\) to yield \(m > \xi/1200\) (matching \(r \ge \xi/4\) and \(m > r/300\) at \(T = 0\)). Notice that at \(T = 0\) the stiffness lower bound \(2t(m/6)^4\) is explicit, whereas at \(T > 0\) the lower bound \(\liminf_\ell \Upsilon_\ell > 0\) is qualitative (with constants depending on \(t, T, \mu\)). We do not claim convergence of \(\Upsilon_\ell\) as \(\ell \to \infty\), equality \(\Upsilon = D\), positive stiffness along cooling schedules \(T_\ell \downarrow 0\), or optimality of the temperature constants \(1/1000\) and \(1/25000\).
\end{remark}

\section{Zero-Temperature Condensation}\label{sec:ground-order}

The quantitative backbone of both our zero-temperature and positive-temperature condensation proofs is a purely algebraic control of discrete simple-cubic lattice sums coupled to a Young-type infrared inequality with a density-dependent polynomial degree.

\subsection{Simple-cubic return bounds}\label{subsec:ground-walks}

On the dual torus \(\Lambda_\ell^* = (2\pi/\ell)\Lambda_\ell\), introduce
\begin{equation}\label{eq:disp-defs}
  \gamma(p) = \frac{1}{3} \sum_{a = 1}^{3} \cos p_a,
  \qquad
  w(p) = \sum_{a = 1}^{3} \sin^2 p_a,
  \qquad
  s(p) = \frac{1}{3} \sum_{a = 1}^{3} \cos^2 p_a,
\end{equation}
and write \([f] = V^{-1} \sum_{p \in \Lambda_\ell^*} f(p)\) for the normalized momentum average; in sums containing \(1/w(p)\) or \(1/\sqrt{w(p)}\), modes with \(w(p) = 0\) are omitted and treated separately. Whenever \(d \in \Nat_{>0}\) is a positive integer and \(2nd < \ell\), character orthogonality in each coordinate collapses \([\gamma(dp)^{2n}]\) into a double binomial convolution of central binomial coefficients, giving the exact finite-torus identity~\eqref{eq:disp-returns} with \(R_n = 36^{-n} \binom{2n}{n} S_n\) and integer binomial sums \(S_n = \sum_{k=0}^{n} \binom{n}{k}^2 \binom{2k}{k}\) matching the simple-cubic walk returns~\cite{guttmann2010,joyce1973}.

To bound \(R_n\) and its tail without Gaussian approximations or Stirling's formula, set \(T(n, k) = \binom{n}{k}^2 \binom{2k}{k}\) and apply creative telescoping~\cite{zeilberger1991} with the explicit certificate \(F(n, k) = k^3(3k - 4n) T(n, k)\). Direct binomial recurrences yield
\begin{multline}\label{eq:walk-telescope}
  (n + 2)^2 \Bigl((n + 2)^2 T(n + 2, k) - \bigl(10(n + 1)(n + 2) + 3\bigr) T(n + 1, k) \\
  + 9(n + 1)^2 T(n, k)\Bigr)
  = F(n + 2, k + 1) - F(n + 2, k).
\end{multline}
Summing \(k\) from \(0\) to \(n + 2\) annihilates the right-hand side and gives the exact three-term recurrence \((n + 2)^2 S_{n+2} - (10(n + 1)(n + 2) + 3) S_{n+1} + 9(n + 1)^2 S_n = 0\). By induction, \((n + 2) S_{n+1} \le 9(n + 1) S_n\), which combines with \((2n + 2) c_{n+1} = (2n + 1) c_n\) for \(c_n = 4^{-n} \binom{2n}{n}\) to prove the ratio bound
\begin{equation}\label{eq:walk-ratio}
  (2n + 4) R_{n + 1} \le (2n + 1) R_n,
  \qquad n \ge 0,
\end{equation}
which implies summability of \((R_n)\). From~\eqref{eq:walk-ratio}, induction yields \((n + 1) R_n \le \tfrac{5}{9} c_n\) for \(n \ge 2\), and combining this with the elementary bound \((3n + 1) c_n^2 \le 1\) proves \(9 n^3 R_n^2 < 1\) for all \(n \ge 2\); starting the same induction at \(n = 5\) sharpens the coefficient to \((n + 1) R_n \le \tfrac{473}{1000} c_n\) for \(n \ge 5\), which gives \(n(n + 1)^2 R_n^2 < \tfrac{3}{40}\) for all \(n \ge 7\). Rewriting~\eqref{eq:walk-ratio} as the telescoping inequality \(R_n \le 2(n + 1) R_n - 2(n + 2) R_{n+1}\) immediately bounds the tail \(\sum_{i = 0}^{m - 1} R_{6 + i} \le 14 R_6 < \tfrac{3}{10}\), yielding \(\sum_{n = 0}^{N - 1} R_n \le \tfrac{27413}{20736} + \tfrac{3}{10}\) and summability of \((R_n)\). A parallel telescoping identity with \((n + 4/3) c_n R_n\) yields \(\sum_{i = 0}^{m - 1} c_{6 + i} R_{6 + i} < \tfrac{3}{110}\), proving Theorem~\ref{thm:walks}(1)--(3).

Next we control singular averages involving \(w(p)^{-1}\) and \(w(p)^{-1/2}\) directly on the discrete torus. Writing \(p_a = 2\pi j_a/\ell\), partitioning each coordinate into four arcs around \(0\) and \(\pi\), and ordering by the largest integer distance \(\mathrm{dist}(2 j_a, \ell\Z)\) (at most four preimages per coordinate distance) yields the parity-independent uniform corner bound
\begin{equation}\label{eq:corner-bound}
  \bigl[\mathbf{1}_{\{0 < \sqrt{w} \le b\}} / w\bigr] \le 1536\, b,
  \qquad b \ge 0.
\end{equation}
Writing \(x = \gamma(2p) = 2s(p) - 1\) gives \(w(p) = \tfrac{3}{2}(1 - x)\). Truncated geometric expansion paired with~\eqref{eq:corner-bound} implies \([s/w] < \tfrac{3}{4}\) and \([1/w] < \tfrac{13}{12}\) for all sufficiently large \(\ell\). To bound inverse square roots without termwise integration at the endpoint \(x = 1\), we construct the polynomial upper bound from a truncated binomial expansion
\begin{equation}\label{eq:binom-envelope}
  P_N(x) = (1 - x) \sum_{j = 0}^{N - 1} c_j x^j + c_N x^N,
  \qquad N\text{ odd},
\end{equation}
which obeys \(P_N(x) + 2(1 - x) P_N'(x) = c_N x^N\), forcing \(P_N(x)^2 / (1 - x)\) to attain its minimum on \([-1, 1)\) at \(x = 0\) and hence \(P_N(x) \ge \sqrt{1 - x}\). Because \(x^N \le 1\) on \([-1, 1]\) and \(\sqrt{w} \le \tfrac{817}{1000} \cdot \tfrac{3}{2}\sqrt{1 - x}\), dividing by \(w = \tfrac{3}{2}(1 - x)\) produces the pointwise majorant with singular remainder
\begin{equation}\label{eq:sqrt-majorant}
  \frac{s(p)^k}{\sqrt{w(p)}}
  \le \frac{817}{1000}\left(s(p)^k \sum_{j = 0}^{N - 1} c_j x^j + \frac{3 c_N}{2 w(p)}\right),
  \qquad k \in \{1, 2\},\quad N\text{ odd}.
\end{equation}
Choosing an odd \(N\) with \(c_N \le 1/2000\) and averaging~\eqref{eq:sqrt-majorant} via~\eqref{eq:disp-returns}, the explicit return tail bounds, and \([1/w] < 13/12\) proves \([s/\sqrt{w}] < 524/1000\) and \([s^2/\sqrt{w}] < 343/1000\) for all sufficiently large \(\ell\). On even tori with \(\ell \ge 6\), averaging over the eight half-period shifts \(p_a \mapsto p_a + \pi\) (which preserve \(\Lambda_\ell^*\) on even sides) flips the signs of \(\cos p_a\) while fixing \(X_a = \cos^2 p_a\); writing \(\gamma_+ = \max(\gamma, 0)\), the sign averages of \(\gamma_+^2\) and \(\gamma_+^4\) equal \(s/6\) and \(\tfrac{7}{54} s^2 - \tfrac{1}{81}\sum_a (X_a - s)^2\), whose variance term vanishes at \(w = 0\) and has mean \(1/4\) on every torus with \(\ell \ge 5\) (equaling \(1/2\) at \(\ell = 4\)), providing exact even-torus bounds on \([\gamma_+^2/\sqrt{w}]\) and \([\gamma_+^4/\sqrt{w}]\).

\subsection{Density-dependent infrared inequality}\label{subsec:ground-dual}

To prove Theorem~\ref{thm:walks}(4), assume \((w a^2)^2 \le C a w B + 4 \theta^2 B^2\) and \(4 f^3 C \le 27 k v^2\) with \(a, B, \theta, f, v \ge 0\) and \(k, w, C > 0\). When \(a > 0\), factoring the hypothesis gives \(w a^3 \le B(C + 2\theta a)\). Splitting \(a = a_1 + a_2\) in the ratio \(C : 2\theta a\) separates the cubic bound \(w a_1^3 \le C B_1\) from the quadratic thermal bound \(w a_2^2 \le 2\theta B_2\) (with \(B_1 + B_2 = B\)); applying the identity \(4(b + v)^3 - 27 b v^2 = (2b - v)^2(b + 4v) \ge 0\) to the cubic part and AM--GM to the thermal part yields~\eqref{eq:thermal-dual}.

For a minority density \(r \in (0, \half]\), set
\begin{equation}\label{eq:ref-poly}
  x_* = 1 - r, \qquad G_* = r x_*, \qquad Z_* = (1 - 2r)^2 - 4 G_*^2, \qquad M_*(x) = 6\bigl(1 - 2r^2 - Z_* x\bigr).
\end{equation}
Rather than using a single fixed test function across all densities, we choose an integer polynomial degree \(n\) adapted to \(r\): \(n = 1\) for \(r \ge 3/10\), \(n = 2\) for \(1/14 \le r < 3/10\), and \(n = \lfloor 1/(2r) \rfloor \ge 7\) for \(0 < r < 1/14\). Define the positive part of the affine function
\begin{equation}\label{eq:affine-test}
  f_{r, n}(x)
  = \left(1 + \frac{1}{3}\left(\frac{4n}{x_*} + \frac{6 Z_*}{M_*(x_*)}\right)(x - x_*)\right)_+.
\end{equation}
On \([0, 1]\), whenever \(f_{r, n}(x) > 0\), the arithmetic mean of three copies of \(f_{r, n}(x)\) and one copy of \(M_*(x)/M_*(x_*)\) equals \(1 + n(x/x_* - 1) \le (x/x_*)^n\); applying the weighted AM--GM inequality therefore gives the sharp pointwise comparison
\begin{equation}\label{eq:test-major}
  f_{r, n}(x)^3 M_*(x) \le \left(\frac{x}{x_*}\right)^{4n} M_*(x_*),
  \qquad x \in [0, 1].
\end{equation}
Moreover, \(f_{r, n}(1) + 3 f_{r, n}(1/3) \le 4\) in all three regimes. In the dilute regime \(r < 1/14\), \(f_{r, n}\) is supported on \(x > 4/5\), where \(w(p) \ge \tfrac{21}{10}(1 - \gamma(p)^2)\); along sufficiently large even tori, Cauchy--Schwarz paired with the geometric return tail and \(n(n + 1)^2 R_n^2 < \tfrac{3}{40}\) (\(n \ge 7\)) proves \([\mathbf{1}_{\{f_{r,n}(\gamma) > 0\}}\gamma_+^{2n}/\sqrt{w}] \le \bigl(56 n(n+1)\bigr)^{-1/2}\). Setting \(a = 7/80\), \(43/1000\), or \((56 n(n+1))^{-1/2}\) across the three regimes, an exact rational polynomial check for the fixed degrees \(n = 1, 2\) verifies
\begin{equation}\label{eq:poly-cert}
  9 a^2 \bigl(5 - 6r - 8r^2 + 12r^3 - 4r^4\bigr)
  < 2\cdot\frac{467}{500}\, r (1 - r)^{4n - 1}.
\end{equation}
In the dilute regime \(0 < r < 1/14\) (where \(n = \lfloor 1/(2r) \rfloor \ge 7\) is unbounded), the elementary bound \(-\log(1 - r) \le r/(1 - r)\) yields \((4n - 1)r/(1 - r) \le 27/13 < 3\log 2\) and hence the uniform lower bound \((1 - r)^{4n - 1} > 1/8\), which combines with \((n + 1)r \ge 1/2\) and \(5 - 6r - 8r^2 + 12r^3 - 4r^4 \le 5\) to establish~\eqref{eq:poly-cert} across all dilute densities. Let \(\alpha_{r, n} = \tfrac{1}{3}(4n/x_* + 6 Z_*/M_*(x_*))\) denote the affine slope in~\eqref{eq:affine-test}, and set \(k = \tfrac{4}{9(1 - r)}\). Consider any nonnegative mode occupation \(a_p\) on \(\Lambda_\ell^*\) obeying \(0 \le a_p \le a_{p=0}\), \([a] = r_\ell\), and \([\gamma a] = G_\ell\), together with an auxiliary nonnegative weight \(B_p^{\mathrm{dual}} \ge 0\) obeying \([B^{\mathrm{dual}}] \le \tfrac{3}{4} G_\ell\) and \((w(p) a_p^2)^2 \le 1.007 A^2 M_*(\gamma(p)) a_p w(p) B_p^{\mathrm{dual}} + 4 \theta^2 (B_p^{\mathrm{dual}})^2\) for every mode with \(w(p) > 0\) and \(\gamma(p) > 0\) (for \(A \ge 1\)). On every mode \(p\) with \(w(p) > 0\) and \(f_{r, n}(\gamma(p)) > 0\) (which forces \(\gamma(p) > 0\)), applying~\eqref{eq:thermal-dual} with \(v(p) = \tfrac{97}{150}(Ar/a)\gamma(p)^{2n}\) satisfies \(4 f_{r, n}(\gamma(p))^3 \cdot 1.007 A^2 M_*(\gamma(p)) \le 27 k v(p)^2\). Modes with \(f_{r, n}(\gamma(p)) = 0\) contribute nothing to the weight \(\mathbf{1}_{\{f_{r, n}(\gamma(p)) > 0\}} \gamma_+(p)^{2n}/\sqrt{w(p)}\) restricted to \(w(p) > 0\) and \(f_{r, n}(\gamma(p)) > 0\), whose average is bounded by \(a\) on sufficiently large even tori. Using \(f_{r, n}(\gamma(p))^2 \le 9 \gamma_+(p)^2\) and \([\gamma_+^2/w] \le 1/8\) on even tori, we sum the modewise inequality over \(\Lambda_\ell^*\) (where the four corners \(w(p) = 0, \gamma(p) \ge 0\) contribute at most \((f_{r,n}(1) + 3 f_{r,n}(1/3))\, a_{p=0}/V\)). Passing to the limit along even tori (where \(r_\ell \to r\), \(G_\ell \to G\), and \(\limsup a_{p=0}/V \le m\)) for any \(0 \le \theta \le r^2/1000\) and \(A G_* - \theta/6 \le G \le A G_*\) yields
\begin{equation}\label{eq:affine-ir}
  r + \alpha_{r, n}(G - G_*)
  \le \bigl(f_{r, n}(1) + 3 f_{r, n}(1/3)\bigr) m
      + k \cdot \frac{3 G}{4}
      + \frac{97}{150} A r
      + \frac{\theta}{2k} \cdot \frac{9}{8}.
\end{equation}
Because \(\alpha_{r, n}(G - G_*) \ge (A - 1) r - \alpha_{r, n}\theta/6\) with \(\alpha_{r, n}\theta \le r/500\), \(k(3G/4) \le \tfrac{1}{3} A r\), and \(\tfrac{\theta}{2k}\cdot\tfrac{9}{8} \le 2\theta \le r/1000\), subtracting the right-hand terms from \(A r\) yields \(4 m \ge A r(1 - \tfrac{1}{3} - \tfrac{97}{150}) - \tfrac{r}{3000} - \tfrac{r}{1000} > r/60\), proving the strict bound \(m > r/240 > r/300\).

\subsection{Two-copy unitary folding}\label{subsec:ground-fold}

To treat all fields \(\mu \in (-6t, 6t)\) without reflection positivity, we use the particle-number-preserving on-site unitary folding on two copies of \(\Lambda_\ell\) introduced in two dimensions in~\cite[Sec.~3.3]{misaki2026} (keeping the uniform field diagonal, in contrast with the zero-field two-copy positivity basis used for correlation inequalities in~\cite{blu2016}). At each site \(x\), the two-copy basis \(\{\lvert 00 \rangle, \lvert 10 \rangle, \lvert 01 \rangle, \lvert 11 \rangle\}\) is rotated on the single-particle subspace into the symmetric and antisymmetric modes
\begin{equation}\label{eq:folded-basis}
  \lvert c \rangle = \frac{\lvert 10 \rangle + \lvert 01 \rangle}{\sqrt{2}},
  \qquad
  \lvert s \rangle = \ii\,\frac{\lvert 10 \rangle - \lvert 01 \rangle}{\sqrt{2}},
\end{equation}
leaving \(\lvert 00 \rangle\) and \(\lvert 11 \rangle\) fixed. With \(P_\alpha = \lvert 00 \rangle\langle \alpha \rvert + \lvert \alpha \rangle\langle 11 \rvert\) (\(\alpha \in \{c, s\}\)), the sum of the two directed single-copy hops on a bond \((x, y)\) becomes \(P_{c,x}^\dagger P_{c,y} + P_{s,x}^\dagger P_{s,y}\), while the cross-copy hop \(b_{x,1}^\dagger b_{y,2} + b_{x,2}^\dagger b_{y,1}\) becomes \(P_{c,x}^\dagger P_{c,y} - P_{s,x}^\dagger P_{s,y}\). Every bond matrix element of the folded two-copy Hamiltonian \(-H_\ell \otimes I - I \otimes H_\ell\) is therefore nonnegative at any chemical potential \(\mu\), because the diagonal field term commutes with the folding unitary.

Periodizing a translation-invariant state onto a cube of side \(\ell\) alters its energy density by at most \(12\abs{t}/\ell\) along boundary faces, which implies convergence of the box pressure to \(p_0(t, \mu)\) and shows that every infinite-volume ground-state cluster point minimizes \(e_{t,\mu}\) for \(t > 0\). Inside the open band \((-6t, 6t)\), testing with a coherent product state of density \(s = (6t + \mu)/(12t) \in (0, 1)\) gives \(-E_{\mathrm{trial}}/V = 6 t s(1 - s) + \mu s\), which strictly exceeds both saturated pressures \(0\) and \(\mu\) and excludes saturation (\(0 < \rho < 1\)) for every finite ground vector and every minimizer. To show that all minimizers agree on every particle-number-conserving (neutral) local monomial \(w\), suppose by contradiction that two minimizers assign different expectations to \(w\). Folding two-copy products and propagating matrix-element positivity along nearest-neighbor paths in three dimensions (using axial permutations and explicit path embeddings) controls all matrix elements between folded configurations with equal total particle number and equal parity of the number of \(\lvert s \rangle\) sites on the compact two-copy minimizing face. Maximizing a suitable real linear functional of the difference over that face selects an extremal (ergodic) two-copy minimizer on which the difference is nonzero; applying a relative \(U(1)\) phase rotation makes the interlayer amplitude real while preserving the difference on neutral observables, after which mean clustering and a variance estimate eliminate the odd \(\lvert s \rangle\)-parity component and force the difference to vanish, yielding uniform convergence over all finite ground vectors regardless of sector crossings. Averaging over global \(U(1)\) rotations selects the unique symmetric minimizer \(\omega_\star\), which is recovered both along the joint limit \((\beta, \ell) \to (\infty, \infty)\) and in the limit obtained by first taking \(T \downarrow 0\) at fixed volume and then taking \(\ell \to \infty\). Convexity of \(p_0(t, \cdot)\) together with unique density across all minimizers gives \(p_0(t, \cdot) \in C^1(\R)\) with \(\partial_\mu p_0(t, \mu) = \rho(\omega)\). At \(\mu = -6t\), saturation of the nearest-neighbor correlation bound forces \(G = \rho\); the hard-core bound on arbitrarily long linear chains then implies \(\rho = 0\), particle-hole symmetry gives the upper endpoint \(\rho = 1\) at \(\mu = 6t\), and continuity yields both edge limits \(\rho_0(t, \mu) \to 0, 1\) as \(\mu \to \mp 6t\).

\subsection{Ground-state condensation for odd and even side lengths}\label{subsec:ground-bec}

Define the finite-torus Fourier modes \(b_p = V^{-1/2} \sum_{x \in \Lambda_\ell} \ee^{\ii p \cdot x} b_x\) for \(p \in \Lambda_\ell^*\) (distinguishing the site-origin operator \(b_0\) at \(x = 0\) from the zero-momentum mode \(b_{p=0}\)). Take a finite fixed-number ground vector \(\psi\) with particle number \(N \le V/2\) (whenever \(N > V/2\), including the higher-density sector at a zero-field crossing on odd-volume tori, particle-hole conjugation maps to the complementary sector while shifting the zero-momentum occupation per site by at most \(1/V\)); replacing \(\psi\) by its entrywise modulus preserves particle number and energy while making \(a_p = \norm{b_p \psi}^2 \le a_{p=0}\). With \(Q_\psi = H_\ell - \langle \psi, H_\ell \psi \rangle I\), set
\begin{equation}\label{eq:ground-mode-defs}
  c_p = \norm{b_p^\dagger \psi}^2,
  \quad
  u_p = \frac{\langle b_p^\dagger \psi, Q_\psi b_p^\dagger \psi \rangle}{t},
  \quad
  v_p = \frac{\langle b_p \psi, Q_\psi b_p \psi \rangle}{t},
  \quad
  B_p = \frac{w(p)(a_p c_p)^2}{a_p u_p + c_p v_p},
\end{equation}
with \(B_p = 0\) whenever the denominator vanishes (treated separately). Writing \(z_\ell = \langle (1 - 2n_0)(1 - 2n_{e_1}) \rangle\), the folded two-copy variational bound and exact double commutator yield, at every \(p \in \Lambda_\ell^*\),
\begin{equation}\label{eq:ground-cubic}
  w(p)\, a_p^3 \le B_p M_p,
  \qquad [B] \le \frac{3}{4} G_\ell,
  \qquad M_p = 12 G_\ell - \frac{\mu}{t}(1 - 2\rho_\ell) - 6 z_\ell \gamma(p),
\end{equation}
together with the coarse uniform bound \(w(p) a_p^3 \le 24 B_p\). On a minimizer, a product trial yields \(G \ge G_*\), and the folded longitudinal comparison yields \(z \ge (1 - 2r)^2 - 4 G^2\). Setting \(A = G/G_* \ge 1\), the limiting affine moment obeys \(M(x) < 1.007 A^2 M_*(x)\) on \([0, 1]\), so for all sufficiently large \(\ell\) we have \(M_p \le 1.007 A^2 M_*(\gamma(p))\) for all \(\gamma(p) \ge 0\). Applying the density-dependent infrared inequality~\eqref{eq:affine-ir} (at \(\theta = 0\)) along sufficiently large even tori proves \(m > r/240 > r/300\) once \(a_{p=0}/V \to m\) is identified.

To identify the zero-momentum weight and remove all parity restrictions, separate the modes with \(w(p) = 0\) and truncate the remaining mode occupations at height \(C\). By the coarse cubic bound and~\eqref{eq:corner-bound}, the discarded weight vanishes uniformly as \(C \to \infty\), while Parseval bounds the sum of squared moduli of the retained real-space background by \(C^2\). We proceed in two stages. First, restricting to odd tori where \(p = 0\) is the sole zero of \(w\) and passing to a convergent subsequence of \(a_{p=0}/V\), the Parseval bound on the truncated occupation background establishes the long-distance limit \(\lim_{\abs{x}\to\infty} g_\omega(x)\) on an arbitrary minimizer \(\omega\), and finite-subset spatial averages identify that limit with \(m(\omega)\). Second, for both odd and even side lengths, the singular Fourier sum \(U_\ell(d) = V^{-1} \sum_{w(p) = 0} \ee^{-\ii p \cdot d} a_p\) is invariant under shifts by \(2\Z^3\); applying the square-sum bound to arbitrarily many separated points in each parity class \(d + 2\Z^3\) and using the already established long-distance limit forces \(U_\ell(d) \to m(\omega)\) for every \(d \in \Z^3\). Because every nonzero corner with \(w(p) = 0\) has at least one coordinate equal to \(\pi\) and hence \(\gamma(p) \le 1/3\),
\begin{equation}\label{eq:corner-squeeze}
  \sum_{a = 1}^{3} \RePart\, U_\ell(e_a) - \RePart\, U_\ell(0)
  \le \frac{2 a_{p=0}}{V}
  \le 2 \RePart\, U_\ell(0).
\end{equation}
Both outer expressions converge to \(2 m(\omega)\), forcing \(a_{p=0}/V \to m(\omega)\) across all odd and even tori alike, while convex decomposition over number sectors handles arbitrary ground superpositions at crossings. Strict positivity \(m > 0\) then proves strict monotonicity of \(\rho_0(t, \cdot)\) on \((-6t, 6t)\): if two distinct fields shared the same density, the variational principle would imply that a phase-aligned extremal minimizer (satisfying \(\omega(b_0) = \sqrt{m} > 0\)) minimizes the energy at both fields, contradicting the local stationarity identity \(\RePart\,\omega(b_0) = 0\) for a shared minimizer; this implies the sign law \(\mathrm{sgn}(\rho - \half) = \mathrm{sgn}(\mu)\). Testing the energy with the coherent product state at density \((6t + \mu)/(12t)\) and its particle-hole image gives \(r \ge \xi/4\), hence \(m > r/300 \ge \xi/1200\).

For the ground-state optical Drude weight, let \(w_j = V^{-1} \abs{\langle \varphi_j, J_k \psi \rangle}^2\) be the volume-normalized spectral intensities and \(x_j \ge 0\) the unscaled excitation energy gaps of \(J_k \psi\), and set \(P_\ell(z) = \sum_j w_j \frac{x_j}{x_j^2 + \nu^2} \cos(x_j z)\) at fixed \(\nu > 0\). For every positive odd integer \(n\), the moment \(\sum_j w_j x_j^n = (2V)^{-1}\langle [J_k, (\ad H_\ell)^n J_k] \rangle\) is a finite linear combination of expectations of number-conserving local monomials satisfying a uniform factorial bound \(C R^n n!\) (because each commutator meets the operator support and increases operator degree by at most two). Comparing two boxes \(\ell, \ell'\) whose moments converge to common limits through the difference \(\Delta P(z) = P_\ell(z) - P_{\ell'}(z)\) via \(\Delta P'' - \nu^2 \Delta P\) and Taylor propagation on compact intervals forces \(\Delta P(0) \to 0\) without assuming a spectral gap, establishing Cauchy convergence to a unique isotropic positive-frequency limit \(K(\ii\nu)\) uniformly over all ground vectors and hence the monotone right limit \(D = \lim_{\nu\downarrow 0} K(\ii\nu) \le 2tG\). Finally, pick a phase-aligned extremal minimizer \(\omega\) with \(\RePart\,\omega(b_0) = \sqrt{m}\) and select a sequence of symmetry-breaking sources \(s_n \downarrow 0\) and diverging boxes \(\ell_n \to \infty\) with the perturbed Hamiltonian \(H_{s_n} = H_{\ell_n} - s_n \sum_x (b_x + b_x^\dagger)\), ground energy \(E_{s_n}\), shifted positive gap operator \(Q_{s_n} = H_{s_n} - E_{s_n} I\), and translation-invariant ground vector \(\psi_n\) obeying \(2(\sqrt{m} - \RePart\langle b_0 \rangle_n) \le s_n\). Expanding the two-copy folded hopping comparison for \(H_{s_n}\) with phase slopes \(1 \pm d\) to second order along \(v \otimes \psi_n + \psi_n \otimes v\) yields
\begin{equation}\label{eq:optical-var}
  2\RePart\langle v, J_k \psi_n \rangle - \langle v, Q_{s_n} v \rangle
  \le t V \bigl((1 + d^2) G_{\ell_n, k} + 2 d \abs{\langle b_0 \rangle_n}^2\bigr)
  \qquad (v \perp \psi_n).
\end{equation}
Inserting \(v = Q_{s_n} (Q_{s_n}^2 + \nu^2)^{-1} J_k \psi_n\), passing along the selected sequence to the common positive-frequency limit, and optimizing at \(d = -m/G\) yields \(D \ge 2t m^2/G > 2t r / 300^2 > 0\), completing Theorem~\ref{thm:ground}.

\section{Zero-Temperature Superfluid Stiffness}\label{sec:canonical-stiffness}

Extending zero-temperature condensation to arbitrary prescribed particle-number sequences and proving strictly positive periodic superfluid stiffness requires controlling finite-volume level crossings directly.

\subsection{Supporting fields for canonical sectors}\label{subsec:canon-sectors}

Within any fixed particle-number sector \(0 \le N \le V\), replacing a canonical ground vector \(\psi \in \mathcal{H}_{\ell, N}\) by its entrywise modulus \(\abs{\psi}\) preserves normalization and cannot raise the energy because all off-diagonal entries of \(H_\ell(t, 0)\) are nonpositive. Consequently \(\abs{\psi}\) is also a ground eigenvector; any zero amplitude must propagate across every nearest-neighbor swap, and because nearest-neighbor transpositions act transitively on configurations of fixed particle number \(N\), every canonical ground vector has strictly nonzero amplitude on every configuration of particle number \(N\) and is unique up to a global phase (simplicity within the sector).

Now suppose two grand-canonical ground vectors \(\psi \in \mathcal{H}_{\ell, m}\) and \(\varphi \in \mathcal{H}_{\ell, n}\) coexist at the same field \(\mu\) with \(n \ge m + 2\). Pick a bond \((x, y)\) and subsets \(S \subset T \subset \Lambda_\ell\) of cardinalities \(m\) and \(n\) with \(x, y \in T \setminus S\). The tensor \(\psi \otimes \varphi\) has nonzero amplitude at \((S, T)\). Applying the on-site folding unitary~\eqref{eq:folded-basis} preserves the sitewise total occupation, so some folded component has double occupancy on \(S\) and single occupancy at \(x, y\); using the local number-difference identity, there is a nonzero folded amplitude carrying the same single-particle state \(\lvert c \rangle\) at both \(x\) and \(y\). Taking entrywise moduli in the folded basis yields another two-copy ground vector whose support propagates under the positive folded hop connecting \((c, c)\) on \((x, y)\) to the doubly-occupied/empty pair \((11, 00)\). That move produces a configuration with at least \(m + 1\) doubly occupied sites, which is impossible because the first copy has only \(m\) particles. Hence \(n \le m + 1\): at any crossing, competing ground-state sectors differ by at most one particle.

For each particle number \(N\), the set of chemical potentials \(\mu\) at which \(\mathcal{H}_{\ell, N}\) contains a grand-canonical ground vector is closed, and the extreme particle numbers \(0\) and \(V\) occur for \(\abs{\mu}\) sufficiently large. Covering \(\R\) by the closed unions for particle numbers \(\le N\) and \(\ge N\) forces an intersection; the bound \(n \le m + 1\) implies that sector \(N\) is itself attained at that intersection, supplying a supporting field \(\mu\) for every \(0 \le N \le V\). Moreover, translation invariance and positivity of off-diagonal amplitudes inside each sector imply that the zero-momentum occupation per site \(V^{-1} \sum_x \langle \psi, b_0^\dagger b_x \psi \rangle\) is real for every finite ground vector \(\psi\).

Given any interior density \(\rho \in (0, 1)\) and any canonical sequence \(N_\ell / V \to \rho\), monotonicity of ground-state particle number in the field brackets any supporting fields \(\mu_\ell\) between two fixed fields straddling \(\rho\), forcing \(\mu_\ell \to \mu\) (the unique field with \(\rho_0(t, \mu) = \rho\)). Compactness of the local states, the vanishing boundary correction, and agreement on number-conserving observables establish local convergence to the unique symmetric minimizer \(\omega_\star\), while the uniform occupation-truncation bound transfers \(a_{p=0}/V \to m(\omega_\star) > r/300\) along \(\mu_\ell \to \mu\). Because the total number operator commutes with both \(H_\ell\) and \(J_k\), the shifted resolvent \(Q_\psi (Q_\psi^2 + \nu^2)^{-1} J_k \psi\) is strictly independent of \(\mu\) on \(\mathcal{H}_{\ell, N_\ell}\), and the nested current commutators agree with those computed at \(\mu = 0\), identifying the canonical optical limit with the grand-canonical Drude weight \(D\) and completing Theorem~\ref{thm:canonical-ground}.

\subsection{Analytic continuation through level crossings}\label{subsec:canon-branch}

Fix a torus \(\Lambda_\ell\), a target field \(\mu\), an axis \(k\), and a particle number \(N\) supported by a field \(\eta\), with canonical unit ground vector \(\psi\), supporting-field ground energy \(E_0 = \langle \psi, H_\ell(t, \eta)\psi \rangle\), and shifted twisted operator \(A(a) = H_\ell^{(k)}(t, \eta; a) - E_0 I\). Because \(\eta\) supports sector \(N\), \(A(0)\) is positive semidefinite on the entire Hilbert space \(\mathcal{H}_\ell\), while inside \(\mathcal{H}_{\ell, N}\) shifting \(\eta\) to \(\mu\) adds only the \(a\)-independent constant \((\eta - \mu)N\) to the sector energy and leaves its twist derivatives unchanged. To differentiate the twisted ground energy \(F_\ell(a)\) directly at \(a = 0\), we consider the finite-dimensional real-analytic map
\begin{equation}\label{eq:implicit-map}
  \Phi(a, u)
  = A(a) P_N u + (I - P_N) u + \bigl(\langle \psi, u \rangle - 1\bigr) \psi
    - \langle \psi, A(a) P_N u \rangle u.
\end{equation}
Sector simplicity implies that the Fr\'echet derivative \(D_u \Phi(0, \psi)\) is invertible, so the real-analytic implicit function theorem produces a unique analytic branch \(a \mapsto u(a)\) near \(a = 0\) with \(u(0) = \psi\). Writing \(z(a) = \langle \psi, A(a) P_N u(a) \rangle\), we have \(z(0) = 0\), hence \(z(a) \ne 1\) near \(a = 0\); projecting \(\Phi(a, u(a)) = 0\) onto \(\mathcal{H}_{\ell, N}^\perp\) gives \((1 - z(a))(I - P_N) u(a) = 0\), so \(u(a) \in \mathcal{H}_{\ell, N}\), while pairing with \(\psi\) yields \(\langle \psi, u(a) \rangle = 1\) and \(A(a) u(a) = e(a) u(a)\) with real-analytic eigenvalue \(e(a) = z(a)\). Compactness on the unit sphere orthogonal to \(\psi\) in \(\mathcal{H}_{\ell, N}\) guarantees that \(E_0 + (\eta - \mu)N + e(a)\) remains the exact minimum energy in sector \(N\) at field \(\mu\) throughout a neighborhood of \(a = 0\).

Complex conjugation of wave functions maps \(H_\ell^{(k)}(a)\) to \(H_\ell^{(k)}(-a)\), so every sector ground energy \(E_N(a)\) is even in \(a\). At a grand-canonical level crossing, the difference \(E_{N_1}(a) - E_{N_2}(a)\) of two competing analytic branches either vanishes identically near \(a = 0\) or has an isolated zero at \(a = 0\); by evenness, one sector realizes the minimum throughout a two-sided neighborhood of \(a = 0\). Differentiating this minimizing branch twice at \(a = 0\) (with tangent \(v = u'(0) \in \mathcal{H}_{\ell, N}\) satisfying \(\langle \psi, v \rangle = 0\) and \(A(0) v = J_k \psi\)) yields
\begin{equation}\label{eq:static-branch}
  \Upsilon_\ell
  = \frac{1}{V} F_\ell''(0)
  = \frac{1}{V}\Bigl(\RePart\langle \psi, C_k \psi \rangle - 2\RePart\langle v, J_k \psi \rangle\Bigr)
  = \frac{1}{\ell} \left.\frac{\dd^2}{\dd\phi^2} F_\ell(\phi/\ell)\right|_{\phi = 0}.
\end{equation}
The two-copy hopping comparison at zero auxiliary phase gives \(\Upsilon_\ell \ge 0\). For any \(\nu > 0\), set \(w = A(0)(A(0)^2 + \nu^2)^{-1} J_k \psi\). Since \(x^3/(x^2 + \nu^2)^2 \le x/(x^2 + \nu^2)\) for all \(x \ge 0\), spectral calculus on the positive semidefinite operator \(A(0)\) yields \(\langle w, A(0) w \rangle \le \RePart\langle w, J_k \psi \rangle\); expanding \(0 \le \langle v - w, A(0)(v - w) \rangle\) with \(A(0) v = J_k \psi\) then implies \(\RePart\langle w, J_k \psi \rangle \le \RePart\langle v, J_k \psi \rangle\), and hence \(\Upsilon_\ell \le K_{\ell, 0}^{(k)}(\ii\nu; \psi)\) for every \(\nu > 0\), proving Theorem~\ref{thm:ground-stiff}(1).

\subsection{Phase deformation along a periodic line}\label{subsec:canon-stiff}

Let \((\psi, v)\) be the minimizing fixed-number ground branch and its first derivative at a supporting field, and write \(u = e_k\). Fix a nonzero displacement \(r \in \Lambda_\ell\) with \(r + u \ne 0\), and assign to every bond \((x, y = x + u)\) the reference site \(z = x - r\). On two copies of \(\Lambda_\ell\), form the cross-copy hop \(T_{xy} = \sum_{\alpha = 1, 2} b_{x,\alpha}^\dagger b_{y, 3 - \alpha}\) and the correlated cross-copy operator \(B_x = T_{xy} T_{zz}\). In the folded basis~\eqref{eq:folded-basis}, \(T_{zz}\) is diagonal with entries in \(\{-1, 0, 1\}\), so both \((C_{xy}^{(2)} \pm B_x)/2\) (where \(C_{xy}^{(2)}\) is the two-copy directed hopping on \((x, y)\)) are entrywise nonnegative. Applying the entrywise modulus comparison to the folded two-copy Hamiltonian with bond phases \((1 + d)a\) and \((1 - d)a\) on these two nonnegative pieces and expanding to second order in \(a\) along \(\Psi = \psi \otimes \psi\) and \(W = v \otimes \psi + \psi \otimes v\) gives
\begin{equation}\label{eq:correlated-hessian}
  V \Upsilon_\ell
  \ge 2 d \RePart\langle W, R \Psi \rangle
      - d \langle \Psi, S \Psi \rangle
      - d^2 \langle \psi, C_k \psi \rangle,
\end{equation}
where \(R = \ii t \sum_x (B_x - B_x^\dagger)\) and \(S = t \sum_x (B_x + B_x^\dagger)\).

Because \(\psi\) and \(v\) lie in a single particle-number sector, terms with two creation or two annihilation operators vanish identically. Writing \(g_\ell(r) = \langle \psi, b_z^\dagger b_{z + r} \psi \rangle \in \R\) and \(p(r) = \sum_{x \in \Lambda_\ell} \ImPart\langle v, (b_x^\dagger b_{x - r} - b_{x - r}^\dagger b_x)\psi \rangle\), tensor expansion and the shift \(x \mapsto x + u\) reduce the two correlated expectations to
\begin{equation}\label{eq:correlated-eval}
  \langle \Psi, S \Psi \rangle = 4 t V\, g_\ell(r) g_\ell(r + u),
  \qquad
  \RePart\langle W, R \Psi \rangle = 2 t \bigl(g_\ell(r)\, p(r + u) - g_\ell(r + u)\, p(r)\bigr).
\end{equation}
Suppose there exists a periodic line \(\mathcal{L} = \{r_0 + j u : j \in \Z/\ell\Z\} \subset \Lambda_\ell \setminus \{0\}\) on which \(g_\ell(r) \ge b > 0\) everywhere. Choosing \(r \in \mathcal{L}\) maximizing the ratio \(p(r)/g_\ell(r)\) forces \(g_\ell(r) p(r + u) - g_\ell(r + u) p(r) \le 0\). Choosing \(d = -b^2 < 0\) in~\eqref{eq:correlated-hessian} makes \(2d\RePart\langle W, R\Psi \rangle \ge 0\), while \(-d\langle \Psi, S\Psi \rangle \ge 4 t V b^4\) and \(\langle \psi, C_k \psi \rangle \le 2 t V\), giving
\begin{equation}\label{eq:line-stiff}
  \Upsilon_\ell \ge 4 t b^4 - 2 t b^4 = 2 t b^4.
\end{equation}

To guarantee such a periodic line on which \(g_\ell(r) \ge b\) with \(b = m(\omega)/6\), recall that (after particle-hole conjugation if necessary) both \(a_{p=0}/V\) and \(U_\ell(0)\) lie within \(b\) of \(m(\omega)\) for all sufficiently large \(\ell\), so the remaining singular modes with \(w(p) = 0\) contribute at most \(2b\) at every displacement. Uniform occupation truncation at error \(b\) leaves a background \(f\) with \(\sum_x \abs{f(x)}^2 \le C^2\) independent of \(\ell\). Every nonzero displacement with \(g_\ell(x) < b\) must therefore satisfy \(\abs{f(x)} \ge b\), limiting the total number of excluded displacements (including \(0\)) to at most \(1 + C^2/b^2\). Since \(\Lambda_\ell\) contains \(\ell^2\) disjoint periodic lines parallel to \(u\), a line avoiding all excluded displacements exists for all sufficiently large \(\ell\). Hence \(\liminf_{\ell\to\infty} \Upsilon_\ell \ge 2t(m(\omega)/6)^4 > 0\), while sending \(\ell \to \infty\) in \(\Upsilon_\ell \le K_{\ell, 0}^{(k)}(\ii\nu; \psi)\) at each fixed \(\nu > 0\) and then taking \(\nu \downarrow 0\) yields \(\limsup_{\ell\to\infty} \Upsilon_\ell \le D\), proving Theorem~\ref{thm:ground-stiff}(2)--(3).

\section{Positive-Temperature Equilibrium}\label{sec:thermal}

Extending the folded two-copy method to fixed positive temperatures \(T > 0\) requires replacing zero-temperature ground-state minimization by the quantum entropy variational principle and controlling noncommuting thermal perturbations without assuming reflection positivity.

\subsection{The thermal local sign rule}\label{subsec:thermal-sign}

For a finite-volume density matrix \(D\) with eigenvalues \(p_i \ge 0\) (\(\sum_i p_i = 1\), \(0 \log 0 = 0\)), the von Neumann entropy \(S(D) = -\sum_i p_i \log p_i\) obeys the Gibbs variational duality
\begin{equation}\label{eq:entropy-dual}
  S(D) = \inf_{A = A^*} \bigl\{\log \Tr \ee^A - \Tr(D A)\bigr\},
\end{equation}
proved directly by Jensen's inequality in the eigenbasis of \(D\) (upper bound) and testing \(A = \log(D + \delta I)\) with \(\delta \downarrow 0\) (lower bound), with equality at the Gibbs state \(\ee^A/\Tr\ee^A\). For any midpoint \(D = (D_1 + D_2)/2\) of dimension \(d = \dim D\), testing~\eqref{eq:entropy-dual} with the regularized logarithm \(A = \log(D + d^{-1} I)\) and pairing it with an auxiliary domination estimate on \(D_1, D_2\) weighted by the shifted eigenvalues \(q_i = p_i + d^{-1}\) (using \(q_i^{-1}\) on each eigenprojector) gives the dimension-independent entropy bound for a mixture \(S(D) \le \half(S(D_1) + S(D_2)) + 3\), whose additive constant vanishes per site in the thermodynamic limit. Factorization of traces on disjoint blocks and cubic tilings with leftover boundary strips (each site bounded by \(\log 2\)) establish that the specific entropy \(s(\omega) = \inf_d d^{-3} S(\omega\vert_{[0,d)^3})\) exists as a limit for every translation-invariant state \(\omega\), is affine on midpoints, and obeys \(0 \le s(\omega) \le \log 2\) (cf.~\cite{ruelle1969}, Sections~7.2 and~7.4). Imposing periodic boundary conditions at energy cost \(12\abs{t}/\ell\) per site yields the variational pressure limit
\begin{equation}\label{eq:thermal-pressure}
  p_T(t, \mu) = \lim_{\ell\to\infty} p_{\ell, T}(t, \mu) = \max_{\omega\text{ TI}} \bigl\{T s(\omega) - e_{t,\mu}(\omega)\bigr\}
\end{equation}
for all \(T > 0\) and \(t, \mu \in \R\), giving \(p_0(t, \mu) \le p_T(t, \mu) \le p_0(t, \mu) + T \log 2\) and identifying every cluster point of periodic Gibbs states (or of homogeneous near-maximizing states) as an equilibrium maximizer.

Now fix \(t > 0\) and consider the compact convex face of translation-invariant equilibrium states of two copies at identical field \(\mu\) and temperature \(T > 0\), which attains pressure \(2 p_T(t, \mu)\) (achieved on products). We establish a \emph{local sign rule} across this entire face, including extremal joinings: for any finite support \(X \subset \Z^3\) and any two folded basis configurations \(i, j\) connected by internal folded hops on \(X\), the reduced density matrix \(q\) satisfies \(q(E_{ij}) \in [0, \infty)\). To prove this without losing an extensive prefactor before taking logarithms, pack \(k\) disjoint translates \(X_1, \dots, X_k\) of \(X\) separated by buffer zones inside \(\Lambda_\ell\) at positive density \(k/V \to d > 0\) and decompose the shifted folded two-copy generator \(H_* = -(H_\ell \otimes I + I \otimes H_\ell)/T + 2V\abs{\mu/T} I\) into entrywise nonnegative Hermitian pieces \(H_* = K + \sum_{\alpha = 1}^{k}(A_\alpha + B_\alpha)\), where \(A_\alpha\) collects internal hops on \(X_\alpha\) and \(B_\alpha \le c I\) collects every bond with exactly one endpoint in \(X_\alpha\) together with the shifted chemical-potential term at every site of \(X_\alpha\), while the buffer zones separate the boundary and on-site terms of distinct translates so that every internal observable on \(X_\alpha\) commutes with the exterior generator \(K\) and with every other translate's remainder \(B_{\alpha'}\) (\(\alpha' \ne \alpha\)). For \(i \ne j\), test \(M = z E_{ij} + \bar{z} E_{ji}\) with \(z \in \{-1, \ii, -\ii\}\) and dyadic \(m = 2^{n+1}\). For small \(v > 0\) independent of \(\ell\), entrywise right-derivative bounds give \(\abs{\ee^{A/m} \ee^{v M}} \le \ee^{v\delta} \ee^{A/m}\) and \(\abs{\ee^{v M}} \le \ee^{v\delta}(I + 2v C)\) (where \(C\) swaps \(i\) and \(j\)). Using the Lie--Trotter limit~\cite{trotter1959} and repeated dyadic trace Cauchy--Schwarz (the Golden--Thompson mechanism~\cite{golden1965,thompson1965}),
\begin{equation}\label{eq:golden-slice}
  \Tr \ee^{H_* + m v \sum_\alpha M_\alpha}
  \le \RePart \Tr\Bigl(\bigl(\ee^{H_*/m} \textstyle\prod_\alpha \ee^{v M_\alpha}\bigr)^m\Bigr).
\end{equation}
Within each slice, let \(G\) denote any iterated finite difference \(\Delta_B F(X) = F(X + B) - F(X)\) of \(F(X) = \ee^{X/m}\) in entrywise nonnegative directions; every such \(G\) is entrywise nonnegative on the nonnegative cone and obeys \(0 \le \Delta_B G(X) \le m^{-1} G(X + mB)\). Splitting each remainder \(B_\alpha\) inductively isolates the internal factor \(\ee^{A_\alpha/m}\) on the unperturbed term, so each translate contributes a multiplicative factor of at most \(\ee^{v\delta}(1 + 2v \ee^c / m)\) to the Schatten \(m\)-norm bound. Letting \(P\) denote the folded periodic restriction of the two-copy equilibrium state onto \(\Lambda_\ell\) yields
\begin{equation}\label{eq:sign-ineq}
  m v k \bigl(q(M) - \delta - 2 \ee^c / m\bigr)
  \le \log \Tr \ee^{H_*} - S(P) - P(H_*)
  = o(V).
\end{equation}
Dividing by \(V\) and sending \(\ell \to \infty\), then \(\delta \downarrow 0\), then \(m \to \infty\) forces \(q(M) \le 0\) for all three choices of \(z\), hence \(q(E_{ij}) \ge 0\).

\subsection{Strict monotonicity of the density}\label{subsec:thermal-eos}

Now restrict to \(0 < T \le t\). At every extremal point of the two-copy equilibrium face, at least one of the folded local states \(\lvert 00 \rangle\) and \(\lvert 11 \rangle\) has strictly positive probability \(p_* > 0\): otherwise every site would be singly occupied across the two copies, all hopping terms would vanish by positivity, and the two-copy pressure would be at most \(\mu + 2 T \log 2\), contradicting a half-filled product trial whose pressure is at least \(\mu + 3t > \mu + 2 T \log 2\) for \(0 < T \le t\). For arbitrary pairs \((i, j)\) of equal total particle number and equal parity of \(\lvert s \rangle\) sites, enlarging the support by a distant site and averaging over box translations uses extremality (mean clustering) to contract the uniform bound \(\RePart[z q(E_{ij})] \le C(P_i + P_j)\) by \((1 - p_*)\) at each step, removing the need for an empty or doubly occupied site inside the support. At an extremal point, averaging the nonnegative expectations of a number-conserving matrix unit multiplied by its translates preserves \(\lvert s \rangle\)-parity and gives \(q(E_{ij})^2 \ge 0\) by mean clustering, so \(q(E_{ij}) \in \R\); extremality extends this conclusion to the entire equilibrium face. Because the folded single-copy monomials in layers \(1\) and \(2\) are complex conjugates, taking the product of any two single-copy equilibria proves that all equilibria agree on every neutral local monomial, whence periodic Gibbs states converge locally to the unique symmetric equilibrium state \(\omega_T(t, \mu)\), continuously in \(\mu\), and \(p_T(t, \cdot)\) is \(C^1\) with \(\partial_\mu p_T(t, \mu) = \rho(\omega_T(t, \mu))\).

To prove strict monotonicity of \(\rho_T(t, \cdot)\) on all of \(\R\) directly, fix \(\mu_1 \ne \mu_2\) and set \(a = \mu_1/T\), \(b = \mu_2/T\), \(u = (a + b)/2\), and \(\Delta = \log(1 + \ee^a) + \log(1 + \ee^b) - 2\log(1 + \ee^u) > 0\). Expanding \(\ee^{-H_\ell(t, 0)/T}\) by finite differences over individual nearest-neighbor bonds gives nonnegative matrices \(Q\) whose diagonal is invariant under flipping any site in the set \(U\) untouched by the bonds appearing in \(Q\). Setting \(Z_Q(x) = \Tr(Q \ee^{x \widehat{N}})\) and \(Z(x) = \sum_Q Z_Q(x)\), factoring out \(((1 + \ee^x)/2)^{\abs{U}}\) on \(U\) and applying \(\ee^y \ge 1 + y\) on the remaining sites gives \(\ee^c Z_Q(a) + \ee^d Z_Q(b) - (2 + c + d) Z_Q(u) \ge \abs{U} \Delta Z_Q(u)\) for every pair of real numbers \(c, d\). Summing over \(Q\) reproduces the sum over all sites \(x\) of the partition function with the bonds incident to \(x\) deleted; deleting those bonds changes quadratic forms by at most \(16t/T\), leaving at least \(\ee^{-16t/T} Z(u)\) per site, and choosing \(c = \log(Z(u)/Z(a))\) and \(d = \log(Z(u)/Z(b))\) and dividing by \(Z(u)\) yields
\begin{equation}\label{eq:midpoint-gap}
  p_{\ell, T}(t, \mu_1) + p_{\ell, T}(t, \mu_2) - 2 p_{\ell, T}\Bigl(t, \frac{\mu_1 + \mu_2}{2}\Bigr)
  \ge T \Delta \ee^{-16t/T}.
\end{equation}
This uniform strict midpoint convexity survives \(\ell \to \infty\) and implies strict monotonicity of \(\rho_T(t, \cdot)\) on \(\R\). Empty and full product trials yield \(\rho_T(t, \mu) \to 0, 1\) as \(\mu \to \mp\infty\), and particle-hole symmetry fixes \(\rho_T(t, 0) = \half\).

To establish~\eqref{eq:thermal-canon-equiv} for every canonical sequence \(N_\ell/V \to \rho \in (0, 1)\), let \(\mu\) be the unique field satisfying \(\rho_T(t, \mu) = \rho\), and set \(Z_n = \Tr(P_n \ee^A)\) with \(A = -H_\ell(t, 0)/T\). Diagonalizing \(A\) and total particle number simultaneously (by adding a large multiple of particle number to separate spectral bands), expanding \(1 + c + E_j - E_i \le \ee^{c + E_j - E_i}\) against a single-site creation or annihilation operator \(B : \mathcal{H}_{\ell, n} \to \mathcal{H}_{\ell, n'}\) of operator norm one yields
\begin{equation}\label{eq:sector-jump}
  Z_n \Bigl((1 + c)\langle B^\dagger B \rangle_n + \RePart\langle B^\dagger [A, B] \rangle_n\Bigr) \le \ee^c Z_{n'}.
\end{equation}
Because \(\abs{\RePart\langle B^\dagger [A, B] \rangle_n} \le 32t/T\), for any \(n, n'\) with densities in \([\delta, 1 - \delta]\), summing adjacent steps gives \(\abs{\log Z_n - \log Z_{n'}} \le (1 + 32t/T)\abs{n - n'}/\delta\). A sector \(M_\ell\) maximizing \(\ee^{\mu M/T} Z_M\) has pressure deficit at most \(T \log(V + 1)/V \to 0\), so agreement on number-conserving observables forces \(M_\ell/V \to \rho\). The bound relating adjacent number sectors then makes \((T/V)\abs{\log Z_{N_\ell} - \log Z_{M_\ell}} \to 0\), showing that every prescribed canonical sequence \(N_\ell/V \to \rho\) attains the same limiting variational value at field \(\mu\), converges locally to \(\omega_T(t, \mu)\), and satisfies \((T/V)\log Z_{N_\ell} \to p_T(t, \mu) - \mu\rho\) (the negative canonical free-energy density).

\subsection{Thermal optical response}\label{subsec:thermal-optics-ir}

For any \(t, T > 0\), \(\mu \in \R\), axis \(k\), and ensemble projection \(P\) (\(I\) or \(P_N\) with \(0 \le N \le V\)), joint diagonalization of \(A = -H_\ell/T\) and particle number computes the directional derivative \([(D\exp)_A(B)]_{ij} = s_{ij} B_{ij}\) by multiplying each matrix entry \(B_{ij}\) of the perturbation \(B\) by the divided difference of the exponential \(s_{ij} = \ee^{A_i}\) whenever \(A_i = A_j\) (including off-diagonal degeneracies \(i \ne j\)) and \(s_{ij} = (\ee^{A_i} - \ee^{A_j})/(A_i - A_j)\) whenever \(A_i \ne A_j\). Dominating every twisted hop by its untwisted modulus shows that the projected partition function is maximal at \(a = 0\), whence \(F_{\ell, T}'(0) = 0\) and
\begin{equation}\label{eq:thermal-curv}
  \Upsilon_\ell
  = \frac{1}{V} \RePart\langle C_k \rangle
    - \frac{1}{V T \Tr R} \sum_{i, j} P_{ii} s_{ij} \abs{(J_k)_{ji}}^2 \ge 0.
\end{equation}
By detailed balance, for any odd real function \(f\) and energy difference \(\Delta_{ij} = T(A_i - A_j)\),
\begin{equation}\label{eq:detailed-balance}
  2 \sum_{i, j} \frac{P_{ii} \ee^{A_i}}{\Tr R} \abs{(J_k)_{ji}}^2 f(\Delta_{ij})
  = \sum_{i, j} \frac{P_{ii} s_{ij}}{T \Tr R} \abs{(J_k)_{ji}}^2 \Delta_{ij} f(\Delta_{ij}).
\end{equation}
Taking \(f(x) = x/(x^2 + \nu^2)\) (\(\nu > 0\)) identifies the left-hand side with \(2\RePart\langle J_k Y_\nu \rangle\), where \(x f(x) \le 1\) (and vanishes at \(\Delta_{ij} = 0\), whereas the static curvature~\eqref{eq:thermal-curv} retains degenerate transitions \(\Delta_{ij} = 0\)), proving \(0 \le \Upsilon_\ell \le K_{\ell, T}^{(k, q)}(\ii\nu)\). Taking \(f(x) = x^n\) for positive odd integers \(n\) identifies the spectral moments with \((2V)^{-1} \RePart\langle [J_k, (\ad H_\ell)^n J_k] \rangle\), where the nested current commutators are independent of \(\mu\) by particle-number conservation, the volume-normalized moments are bounded uniformly by \(C R^n n!\), and all moments obey the same cubic axis symmetry as at \(T = 0\). For \(0 < T \le t\), local convergence of both ensembles to the same equilibrium state \(\omega_T(t, \mu)\) therefore forces the limiting moments to agree and yields a single common optical Drude weight \(D = \lim_{\nu\downarrow 0}\lim_{\ell\to\infty} K_{\ell, T}^{(k, q)}(\ii\nu) \in [0, 2t\,G(\omega_T(t, \mu))]\) across all three axes, the grand-canonical state, and every matching canonical sequence.

To obtain the thermal infrared bound in the full grand-canonical trace (in the spirit of the Falk--Bruch relation between fluctuations, Duhamel inner products, and double commutators~\cite{fb1969}), set \(S(X) = \langle X^\dagger X \rangle\), \(F(X) = -\RePart\langle X^\dagger [A, X] \rangle\), and \(Q(X) = (\Tr \ee^A)^{-1} \RePart \Tr((D\exp)_A[X^\dagger] X)\). Since \(s_{ij} \ge \ee^{(A_i + A_j)/2}\) implies \((\ee^{A_i} + \ee^{A_j})^2 \le s_{ij}^2 ((A_i - A_j)^2 + 4)\), Cauchy--Schwarz gives
\begin{equation}\label{eq:thermal-cs}
  \bigl(S(X) + S(X^\dagger)\bigr)^2 \le Q(X)\bigl(F(X) + F(X^\dagger) + 4 Q(X)\bigr),
  \qquad F(X) \ge -S(X^\dagger).
\end{equation}
With the Fourier convention \(b_p = V^{-1/2} \sum_x \ee^{\ii p \cdot x} b_x\), apply~\eqref{eq:thermal-cs} on two independent copies to \(X_p = b_p^\dagger \otimes b_p\), set \(B_p = Q(X_p)/(2\theta)\) (\(\theta = T/t\)), \(U_p = F(b_p^\dagger)\), and \(W_p = F(b_p)\), and write \(n_p = S(b_p)\) and \(a_p = \min(n_p, n_p + 1 - 2\rho_\ell)\) for the minority occupation. This yields the exact quartic thermal mode inequality
\begin{equation}\label{eq:thermal-fourth}
  a_p^4 \le \theta(U_p + W_p + 1)\, a_p B_p + 4 \theta^2 B_p^2,
\end{equation}
where \(\theta(U_p + W_p) = 12 G_\ell - (\mu/t)(1 - 2\rho_\ell) - 6 z_\ell \gamma(p)\) by the thermal double commutator. Simultaneously, applying phases \((u \pm v) x\) to the two entrywise nonnegative folded hopping combinations along axis \(k\), setting \((u, v) = (0, 1)\), and differentiating twice in \(x\) at \(x = 0\) shows \(Q(J_{\mathrm{aux}}) \le 4 t T V G_\ell\) for \(J_{\mathrm{aux}} = 2t \sum_p \sin p_k (X_p + X_p^\dagger)\). Single-copy \(U(1)\) rotation and translation covariance orthogonalize distinct momenta and opposite transfer signs without choosing eigenvectors at crossings, so \(Q(J_{\mathrm{aux}}) = 16 t T \sum_p \sin^2 p_k B_p\), and summing over the three axes proves the universal thermal sum rule
\begin{equation}\label{eq:thermal-sumrule}
  \sum_{p \in \Lambda_\ell^*} w(p)\, B_p \le \frac{3}{4} V G_\ell.
\end{equation}
Defining the weighted intercopy susceptibility \(B_p^{\mathrm{dual}} = w(p) B_p\) (so \([B^{\mathrm{dual}}] \le \tfrac{3}{4} G_\ell\)) and multiplying~\eqref{eq:thermal-fourth} by \(w(p)^2\) converts it to
\begin{equation}\label{eq:thermal-fourth-weighted}
  \bigl(w(p)\, a_p^2\bigr)^2
  \le \theta(U_p + W_p + 1)\, a_p w(p) B_p^{\mathrm{dual}} + 4 \theta^2 (B_p^{\mathrm{dual}})^2,
\end{equation}
which has the form of the first inequality required in Theorem~\ref{thm:walks}(4).

\subsection{Grand-canonical condensation at low temperature}\label{subsec:thermal-bec}

For any fixed \(0 < T \le t\) and \(\mu \in \R\), \eqref{eq:thermal-fourth-weighted} and~\eqref{eq:thermal-sumrule} give a uniform occupation-truncation bound on all momenta with \(w(p) > 0\). Passing first along odd tori (where \(p = 0\) is the sole singular zero of \(w\)) establishes \(\lim_{\abs{x}\to\infty} g_{\omega_T}(x) = m(\omega_T)\) via finite-subset spatial averages; combining~\eqref{eq:corner-bound} with the parity-class squeeze~\eqref{eq:corner-squeeze} then gives \(n_{p=0}/V \to m(\omega_T(t, \mu))\) as \(\ell \to \infty\) through both odd and even side lengths.

When \(\theta = T/t \le r^2/1000\) (with \(r = r(\omega_T(t, \mu))\)), the local sign rule on the \((c, s)\) exchange gives \(z \ge (1 - 2r)^2 - 4 G^2\), while product-state pressure trials at densities \(\rho\), \(0\), and \(1\) yield \(G_* - \theta/6 \le G \le r\) and \(\abs{\mu} r \le 6 t G + T\) (using \(s \le \log 2 \le 1\)). Putting \(A = \max(1, G/G_*)\), the limiting thermal first moment \(M(x) = 12 G - (\mu/t)(1 - 2\rho) - 6 z x\) obeys \(M(x) + \theta \le A^2 M_*(x) + \theta/r + \theta < 1.007 A^2 M_*(x)\) on \([0, 1]\) since \(M_*(x) \ge 6r\). Applying the density-dependent infrared inequality~\eqref{eq:affine-ir} to~\eqref{eq:thermal-fourth-weighted} and~\eqref{eq:thermal-sumrule} along sufficiently large even tori (using \(a_{p=0} \le n_{p=0}\) with \(n_{p=0}/V \to m(\omega_T(t, \mu))\)) proves \(m(\omega_T(t, \mu)) > r/240 > r/300\).

Finally, for any fixed unsaturated field \(\mu \in (-6t, 6t)\) with \(\xi = 1 - \abs{\mu}/(6t)\) and \(0 < \theta \le \xi^2/25000\), we immediately have \(T \le t\). Testing the thermal pressure with a product state at density \(x = \xi/2\) (or \(1 - \xi/2\) when \(\mu > 0\)) and comparing against the saturated pressure gives \(6t x(1 - x) - \abs{\mu} x \le (6t - \abs{\mu}) r + T\), i.e., \(\tfrac{3}{2} t \xi^2 \le 6 t \xi r + t \xi^2/25000\), which forces \(r \ge \xi/5\). Consequently \(\theta \le \xi^2/25000 = (\xi/5)^2/1000 \le r^2/1000\), and the internal bound \(m > r/240\) yields \(m(\omega_T(t, \mu)) > (\xi/5)/240 = \xi/1200\), proving the order statements of Theorem~\ref{thm:thermal}(2)--(3).

\section{Positive-Temperature Superfluid Stiffness}\label{sec:thermal-stiffness}

Local convergence of canonical states \(\omega_{\ell, T, N_\ell}^{\mathrm{can}} \to \omega_T(t, \mu)\) alone does not rule out macroscopic weight concentrating at a nonzero momentum such as \(p = (2\pi/\ell, 0, 0)\), nor does it imply positive periodic helicity modulus in a single prescribed particle-number sector. Both obstacles are overcome simultaneously by a two-copy trace with spatial inversion in the second copy that preserves the exact single-sector projection \(P_N\) even under a nonzero real Peierls twist.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.94cm,y=0.96cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries] at (-0.30,5.15) {(a)};

\draw[black,line width=1.0pt] (1.05,1.15) -- (1.05,4.20);
\draw[black,line width=1.0pt] (6.65,1.15) -- (6.65,4.20);

\fill[becfill] (3.10,1.15) rectangle (4.60,4.20);
\draw[becblue,densely dashed,line width=0.75pt] (3.10,1.15) -- (3.10,4.20);
\draw[becblue,densely dashed,line width=0.75pt] (4.60,1.15) -- (4.60,4.20);

\draw[subgray,line width=0.85pt] (1.05,3.40) -- (3.10,3.40);
\draw[subgray,line width=0.85pt] (4.60,3.40) -- (6.65,3.40);
\draw[subgray,line width=0.85pt] (1.05,2.00) -- (3.10,2.00);
\draw[subgray,line width=0.85pt] (4.60,2.00) -- (6.65,2.00);

\draw[becblue,line width=1.45pt] (3.10,3.40) -- (4.60,3.40);
\draw[warmorange,dash dot,line width=1.45pt] (3.10,2.00) -- (4.60,2.00);

\draw[rpvermilion,line width=1.15pt,<->] (3.85,2.10) -- (3.85,3.30);
\fill[rpvermilion] (3.85,2.70) circle (2.2pt);
\node[anchor=west,font=\scriptsize\bfseries,text=rpvermilion] at (3.95,2.70) {\(D_0\)};

\fill[becblue] (1.05,3.40) circle (2.3pt);
\draw[becblue,fill=white,line width=1.0pt] (1.05,2.00) circle (2.3pt);
\fill[becblue] (6.65,3.40) circle (2.3pt);
\draw[becblue,fill=white,line width=1.0pt] (6.65,2.00) circle (2.3pt);

\draw[subgray,densely dotted,line width=0.8pt] (1.05,3.40) .. controls (0.45,3.02) and (0.45,2.38) .. (1.05,2.00);
\draw[subgray,densely dotted,line width=0.8pt] (6.65,3.40) .. controls (7.25,3.02) and (7.25,2.38) .. (6.65,2.00);

\node[anchor=south,font=\scriptsize] at (1.05,4.28) {\(\Omega_z\) (\(P_N\))};
\node[anchor=south,font=\scriptsize] at (6.65,4.28) {\(\Omega_z\) (\(P_N\))};
\node[anchor=east,font=\scriptsize,text=subgray] at (0.50,3.40) {\(\sigma\)};
\node[anchor=east,font=\scriptsize,text=subgray] at (0.50,2.00) {\(\sigma \circ r_z\)};

\node[anchor=south,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=becblue] at (3.85,3.48) {\(c\): \(a + d\)};
\node[anchor=north,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=warmorange] at (3.85,1.92) {\(s\): \(a - d\)};
\node[anchor=south,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (2.08,3.48) {\(A_a\)};
\node[anchor=south,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (5.62,3.48) {\(A_a\)};
\node[anchor=north,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (2.08,1.92) {\(R_z A_a^{\mathsf T} R_z = A_a\)};

\draw[black,line width=0.6pt,<->] (3.10,0.92) -- (4.60,0.92);
\node[anchor=north,font=\scriptsize,text=becblue] at (3.85,0.88) {\([-e, e]\)};
\draw[subgray,line width=0.55pt,<->] (1.05,0.22) -- (6.65,0.22);
\node[anchor=north,font=\scriptsize,text=subgray] at (3.85,0.16) {Imaginary-time span \(1/2\) at test twist \(a = x/\sqrt{V}\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (7.85,5.15) {(b)};

\begin{scope}[shift={(8.85,3.25)}]
  \draw[black,line width=0.7pt] (0,0) rectangle (1.55,1.05);
  \fill[becfill] (1.55,0) rectangle (3.10,1.05);
  \draw[black,line width=0.7pt] (1.55,0) rectangle (3.10,1.05);
  \draw[black,line width=0.7pt] (3.10,0) rectangle (4.65,1.05);
  \fill[becfill] (4.65,0) rectangle (6.05,1.05);
  \draw[black,line width=0.7pt] (4.65,0) rectangle (6.05,1.05);

  \fill[black] (0.78,0.52) circle (2.4pt);
  \node[anchor=south,font=\scriptsize] at (0.78,0.60) {\(0\)};
  \draw[rpvermilion,fill=white,line width=1.1pt] (2.32,0.52) circle (2.4pt);
  \node[anchor=south,font=\scriptsize,text=rpvermilion] at (2.32,0.60) {\(z_\ell\)};

  \draw[subgray,line width=0.6pt,<->] (0,1.22) -- (1.55,1.22);
  \node[anchor=south,font=\scriptsize,text=subgray] at (0.78,1.25) {\(d\)};
  \node[anchor=east,font=\scriptsize,text=subgray] at (-0.12,0.52) {Layer \(0\)};
\end{scope}

\begin{scope}[shift={(8.85,1.15)}]
  \draw[black,line width=0.7pt] (0,0) rectangle (1.55,1.05);
  \fill[warmfill] (1.55,0) rectangle (3.10,1.05);
  \draw[black,line width=0.7pt] (1.55,0) rectangle (3.10,1.05);
  \draw[black,line width=0.7pt] (3.10,0) rectangle (4.65,1.05);
  \fill[warmfill] (4.65,0) rectangle (6.05,1.05);
  \draw[black,line width=0.7pt] (4.65,0) rectangle (6.05,1.05);

  \draw[rpvermilion,fill=white,line width=1.1pt] (2.32,0.52) circle (2.4pt);
  \node[anchor=north,font=\scriptsize,text=rpvermilion] at (2.32,0.44) {\(z_\ell\)};
  \fill[black] (3.88,0.52) circle (2.4pt);
  \node[anchor=north,font=\scriptsize] at (3.88,0.44) {\(2 z_\ell\)};

  \node[anchor=east,font=\scriptsize,text=subgray] at (-0.12,0.52) {Layer \(1\)};
\end{scope}

\draw[becblue,line width=1.2pt,<->] (11.17,2.28) -- (11.17,3.17);
\draw[becblue,line width=1.2pt,<->] (14.20,2.28) -- (14.20,3.17);
\node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=becblue] at (11.28,2.72) {swap (\(\chi = 1\))};
\node[anchor=center,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (9.62,2.72) {keep (\(\chi = 0\))};

\node[anchor=north,font=\scriptsize,text=subgray] at (11.88,0.86)
  {\(c(z_\ell) \ge 1/2,\quad c(e_i) \le 2/d \to 0\)};
\node[anchor=north,font=\scriptsize,text=subgray] at (11.88,0.34)
  {\(g_\ell(z_\ell + e_i) - g_\ell(z_\ell - e_i) \to 0\)};
\end{tikzpicture}
\caption{Geometric constructions underlying positive-temperature single-sector stiffness and long-distance correlation convergence. (a) Two-copy trace with spatial inversion in the second copy (Section~\ref{subsec:stiff-mirror}): inverting the second copy by \(r_z(x) = z - x\) satisfies \(R_z A_a^{\mathsf T} R_z = A_a\) at every real Peierls twist \(a\), while exchanging the occupations of inversion-related sites cancels terms with unequal folded states while preserving the particle number, rendering the folded boundary \(\Omega_z\) entrywise nonnegative inside any fixed-number projection \(P_N\). Applying opposite phase shifts \(+d\) and \(-d\) about the common twist \(a\) on the two folded channels over the short imaginary-time window \([-e, e]\) yields the projected infrared bound~\eqref{eq:sector-ir} for any fixed sector \(0 \le N \le V\); for either Gibbs ensemble at fixed \(0 < T \le t\) converging locally to \(\omega_T\) with \(m > 0\), evaluating the window estimate at the test twist \(a = x/\sqrt{V}\) forces a strictly positive lower bound on the zero-twist helicity modulus \(\Upsilon_\ell = F_\ell''(0)/V\) for all sufficiently large \(\ell\) (\(\liminf_\ell \Upsilon_\ell > 0\)). (b) Exchanging two layers on alternating strips of the torus (Section~\ref{subsec:spatial-strip}): aligning both copies by physical coordinate \(y = x + b z_\ell\) into strips of width \(d \to \infty\) along the maximal cyclic-distance axis of \(z_\ell\) swaps layers on \(\chi(r + y_k) = 1\) strips, separating \((0, z_\ell)\) with probability at least \(1/2\) while cutting at most \(2/d\) of nearest-neighbor bonds.}
\label{fig:mechanisms}
\end{figure}

\subsection{Two-copy trace with spatial inversion}\label{subsec:stiff-mirror}

Fix an axis \(k \in \{1, 2, 3\}\), a real Peierls phase \(a \in \R\), a chemical potential \(\mu_0 \in \R\) entering the Hamiltonian, and an ensemble projection \(P\) (either \(P = I\) with \(\mu_0 = \mu\) in the grand-canonical ensemble, or \(P = P_N\) with \(0 \le N \le V\) and \(\mu_0 = 0\) in a canonical sector). Define the dimensionless twisted generator \(A_a = -H_\ell^{(k)}(t, \mu_0; a)/T\), the projected partition function \(Z(a) = \Tr(P \ee^{A_a})\), the normalized square root of the projected Boltzmann weight \(U_a = Z(0)^{-1/2} P \ee^{A_a/2}\) (obeying \(\norm{U_a}_2^2 = Z(a)/Z(0) \le 1\)), and the two-copy generator \(G_a = A_a \otimes I + I \otimes A_a\).

For each \(z \in \Lambda_\ell\), define the inversion \(r_z(x) = z - x\) and let \(R_z\) be the induced configuration permutation. Because transposition reverses directed bonds and \(r_z\) reverses them back, \(R_z A_a^{\mathsf T} R_z = A_a\) holds identically at every real phase \(a\) and every parity of \(\ell\). Vectorizing \(U_a\) through the reflected boundary vector
\begin{equation}\label{eq:reflected-vec}
  \Omega_z = \sum_{\sigma : P_{\sigma\sigma} = 1} \lvert \sigma, \sigma \circ r_z \rangle,
  \qquad
  \Psi_z(a) = Z(0)^{-1/2} \ee^{G_a/4} \Omega_z
\end{equation}
gives \(\langle \Omega_z, \ee^{G_a/2} \Omega_z \rangle = Z(a)\) (Figure~\ref{fig:mechanisms}(a)). Crucially, applying the product of on-site folding unitaries~\eqref{eq:folded-basis} to \(\Omega_z\) (up to an irrelevant overall phase) produces entries
\begin{equation}\label{eq:folded-boundary}
  \sum_{\sigma : P_{\sigma\sigma} = 1} \prod_{x \in \Lambda_\ell} \overline{u_{(\sigma_x, \sigma_{r_z x}),\, \alpha_x}}.
\end{equation}
Each fixed point of \(r_z\) contributes a nonnegative factor; each two-element orbit \(\{x, r_z x\}\) with equal folded site states \(\alpha_x = \alpha_{r_z x}\) contributes a nonnegative product; and whenever \(\alpha_x \ne \alpha_{r_z x}\), exchanging the occupations \((\sigma_x, \sigma_{r_z x})\) at the two inversion-related sites negates the product while preserving the total particle number \(\sum_y \sigma_y\). Consequently, every folded entry of \(\Omega_z\) is real and nonnegative inside any fixed-number projection \(P_N\).

On the folded two-copy generator, apply opposite phase shifts \(+d\) on the \(c\)-channel \(P_{c,x}^\dagger P_{c,y}\) and \(-d\) on the \(s\)-channel \(P_{s,x}^\dagger P_{s,y}\) about the common twist \(a\) (conjugating reverse hops), obtaining a generator \(G_{a, d}\) with derivative \(Q_a = \partial_d G_{a, d}\vert_{d=0}\). Set the volume-independent constants
\begin{equation}\label{eq:window-consts}
  K = 64\Bigl(1 + \Bigl\lvert\frac{t}{T}\Bigr\rvert + \Bigl\lvert\frac{\mu_0}{T}\Bigr\rvert\Bigr),
  \quad
  e = \frac{1}{1024 K},
  \quad
  C_s = 512 K + 2(512 K)^2,
  \quad
  C_d = 32 \cdot 1024 K.
\end{equation}
Let \(D_0 = V^{-1}\sum_x (b_{x,1}^\dagger b_{x,2} + b_{x,2}^\dagger b_{x,1})\) (diagonal in the folded basis with spectrum in \([-1, 1]\)), and define \(F_D(a, d) = \langle \Psi_z(a), \ee^{-e G_a} \ee^{e G_{a, d}} D\, \ee^{e G_{a, d}} \ee^{-e G_a} \Psi_z(a) \rangle\) and \(F = F_I\). After a scalar shift, every matrix entry of the positive-time exponentials and folded boundaries is a nonnegative linear combination of phase characters \(\ee^{\ii(ua + vd)}\), so \(F\) and \(F \pm F_{D_0}\) are pointwise limits of finite sums of \(\ee^{\ii(ua + vd)}\) with nonnegative coefficients. Defining the Hermitian integrated operator \(B_a = \int_{-e}^{e} \ee^{s G_a} Q_a \ee^{-s G_a}\,\dd s\) and \(I_z(a) = \RePart\langle D_0 \Psi_z(a), B_a \Psi_z(a) \rangle\), expanding nested local commutators (each overlap contributes a factor of at most \(2\) and gives \((16K)^n n!\) at order \(n\)) bounds the second derivative discrepancy by \(C_s V\) and the negative-time commutator by \(C_d\). Taking symmetric finite differences in the phase variables before differentiating yields, for all real \(a, \lambda\),
\begin{equation}\label{eq:window-bounds}
  \norm{B_a \Psi_z(a)}^2 \le 2 C_s V,
  \qquad
  2\lambda I_z(a) \le 2\lambda^2 \Bigl(1 - \frac{Z(a)}{Z(0)}\Bigr) + C_s V + 2\abs{\lambda} C_d,
\end{equation}
while positivity of the Fourier coefficients implies \(1 - Z(2a)/Z(0) \le 4(1 - Z(a)/Z(0))\); iterating this inequality and using the second-order expansion at \(a = 0\) gives
\begin{equation}\label{eq:loss-to-curv}
  2\Bigl(1 - \frac{Z(a)}{Z(0)}\Bigr) \le \frac{a^2 V \Upsilon_\ell}{T}.
\end{equation}

\subsection{Single-sector infrared bounds}\label{subsec:stiff-sector-bec}

Write \(B(s) = \ee^{s A_a} B \ee^{-s A_a}\) for single-copy imaginary-time evolution, \((X, Y)_2 = \RePart\Tr(X^\dagger Y)\) for the real Hilbert--Schmidt inner product, and put
\begin{equation}\label{eq:mirror-modes}
  Y_p(s) = b_p^\dagger(s)\, U_a\, b_p^\dagger(-s),
  \qquad
  E_p(s) = \bigl(Y_p(0),\, Y_p(s) + Y_p(-s)\bigr)_2,
  \qquad
  W_p = \frac{2t}{T} \sin(p_k - a).
\end{equation}
Under reflection by \(r_z\), a momentum-\(p\) component of the interlayer transfer acts as \(\ee^{\ii p \cdot z} Y_p(s) + \ee^{-\ii p \cdot z} Y_p(s)^\dagger\); its two summands alter particle number by \(+2\) and \(-2\) and are orthogonal in the Hilbert--Schmidt inner product even for \(P = I\). Averaging over \(z \in \Lambda_\ell\) diagonalizes the momentum sum and tests the integrated current against any real weight \(f_p\) via \(\mathcal{C}_a(f) = \int_{-e}^{e} \sum_p f_p W_p E_p(s)\,\dd s\), with \(\mathcal{C}_a(V^{-1}) = V^{-1}\sum_z I_z(a)\). Combining Cauchy--Schwarz with~\eqref{eq:window-bounds}--\eqref{eq:loss-to-curv} yields
\begin{equation}\label{eq:center-tests}
  \lambda \mathcal{C}_a(f) \le \lambda^2 \sum_p f_p^2 \norm{Y_p(0)}_2^2 + C_s V,
  \qquad
  2\lambda \mathcal{C}_a(V^{-1}) \le \frac{\lambda^2 a^2 V \Upsilon_\ell}{T} + C_s V + 2\abs{\lambda} C_d,
\end{equation}
where the first inequality holds for all real \(a, \lambda \in \R\) (including \(a = 0\)) and the second holds for all \(a > 0\) and \(\lambda \in \R\).

Set \(n_p(a) = \norm{b_p U_a}_2^2\) and \(S_p(a) = \norm{Y_p(0)}_2^2 + n_p(a)^2\). Commuting \(b_p\) past \(b_p^\dagger(s)\) inside the trace and passing to the joint number-energy eigenbasis (where the neutral operators \(X_{\pm s/2} = b_p(\mp s/2)^\dagger b_p(\mp s/2)\) preserve the projection \(P\), and the dimensionless spectral differences \(x = A_i - A_j\) obey \(0 \le \ee^{sx} + \ee^{-sx} - 2 \le x(\ee^{x/2} - \ee^{-x/2})\) for \(\abs{s} \le 1/2\)) produces a nonnegative remainder \(R_p(s)\) satisfying \(S_p(a) \le E_p(s) + R_p(s)\) with \(\sum_p R_p(s) \le C_R V\) uniformly in \(P, a, k, \ell\) for \(\abs{s} \le e\) (via Parseval and bounds on single and nested commutators). Choosing \(f_p = W_p\) and \(\lambda = e\) in the first bound of~\eqref{eq:center-tests} and integrating over \([-e, e]\) proves the \emph{projected infrared bound}
\begin{equation}\label{eq:sector-ir}
  \sum_{p \in \Lambda_\ell^*} \sin^2(p_k - a)\, \bigl(\norm{Y_p(0)}_2^2 + n_p(a)^2\bigr)
  \le C_I V,
  \qquad C_I = \frac{C_s}{e^2 (2t/T)^2} + 2 C_R,
\end{equation}
valid at every real twist \(a\) and every single-sector projection \(P_N\) (\(0 \le N \le V\)).

At \(a = 0\), summing~\eqref{eq:sector-ir} over \(k = 1, 2, 3\) gives \(\sum_p w(p) n_p(0)^2 \le 3 C_I V\). Truncating nonsingular occupations at height \(R/\delta^2\) loses at most \(3 C_I/R + 1536 R \delta\) uniformly in \(N\) and \(\ell\) by~\eqref{eq:corner-bound}, while Parseval bounds the retained background by \((R/\delta^2)^2\). Defining the thermal singular sum \(U_\ell^{(T)}(d) = V^{-1}\sum_{w(p) = 0} \ee^{-\ii p \cdot d} n_p(0)\), since every prescribed canonical sequence \(N_\ell/V \to \rho\) converges locally to \(\omega_T(t, \mu_\rho)\) at the matching field \(\mu_\rho\) (with \(\rho_T(t, \mu_\rho) = \rho\)) throughout \(0 < T \le t\) (Theorem~\ref{thm:thermal}(2)), comparing correlations on each parity class \(d + 2\Z^3\) via~\eqref{eq:corner-squeeze} identifies the canonical zero-momentum occupation per site \(n_{p=0}(0)/V \to m(\omega_T(t, \mu_\rho))\) for both odd and even side lengths. Inside the canonical low-temperature region \(0 < T/t \le r^2/1000\), this yields \(m(\omega_T(t, \mu_\rho)) > r/300\) for every canonical sequence \(N_\ell/V \to \rho\).

\subsection{Stiffness from a real twist of order \(V^{-1/2}\)}\label{subsec:stiff-real}

Assume \(0 < T \le t\) and consider either the grand-canonical ensemble at field \(\mu_0 = \mu_\rho\) or a canonical sequence \(N_\ell/V \to \rho\) (with \(\mu_0 = 0\)) converging locally to \(\omega_T(t, \mu_\rho)\) with \(m = m(\omega_T(t, \mu_\rho)) > 0\). Put \(R(U) = \sum_{p \ne 0} \norm{b_p^\dagger U b_p^\dagger}_2^2\) and \(m(U) = \norm{b_{p=0} U}_2^2 / V\). At \(a = 0\), \eqref{eq:sector-ir} together with the lower bound \(w(p) \ge \ell^{-2}\) on nonzero values of \(w(p)\) controls all regular modes \(w(p) > 0\), while the operator-norm bound \(\norm{Y_p(0)}_2^2 \le V n_p(0)\) controls the nonzero singular modes \(w(p) = 0, p \ne 0\); summing over \(p \ne 0\) gives \(R(U_0) \le (3 C_I/\ell + \RePart\, U_\ell^{(T)}(0) - n_{p=0}(0)/V) V^2\), so \(R(U_0)/V^2 \to 0\) and \(m(U_0) \to m\). To perturb to the small real twist \(a = x/\sqrt{V}\) (\(0 < x \le 1\)), Jensen's inequality in the untwisted joint eigenbasis gives \(2\RePart\Tr(U_0 U_a) \ge 2 + \Tr(U_0^2(A_a - A_0))\); symmetrizing in \(\pm a\) cancels the current and yields the Hilbert--Schmidt stability estimate
\begin{equation}\label{eq:hs-close}
  \norm{U_a - U_0}_2^2 \le \frac{2t}{T} V a^2 = \frac{2t}{T} x^2.
\end{equation}
Fixing \(0 < 4b < m\), choosing \(x \in (0, 1]\) sufficiently small makes \(R(U_a)/V^2\) arbitrarily small while keeping \(m(U_a) \ge b\) for all sufficiently large \(\ell\).

Now fix a single axis \(k\) and split \(\Lambda_\ell^*\) into the planes \(\Pi_k = \{p : \sin p_k = 0\}\) (comprising \(p_k = 0\), plus \(p_k = \pi\) when \(\ell\) is even) and their complement \(\Pi_k^c\). On \(\Pi_k\), \(W_p = -(2t/T) \sin a \cos p_k\), the zero mode satisfies \(E_0(s) \ge b^2 V^2 - C_R V\), and all other modes in \(\Pi_k\) contribute at most \(2\sqrt{C_Y}\, V \sqrt{R(U_a)}\) by Cauchy--Schwarz, where \(C_Y = (2048 K)^4\) bounds \(\sum_p \norm{Y_p(s)}_2^2 / V^2\) uniformly for \(\abs{s} \le e\). For small \(x\) and large \(\ell\), this forces \(\sum_{p \in \Pi_k} \cos p_k\, E_p(s) \ge \half b^2 V^2\) uniformly in \(\abs{s} \le e\), contributing at most \(-2 e (t/T) x (b^2/2)\sqrt{V}\) to \(\mathcal{C}_a(V^{-1})\). Off \(\Pi_k\), the periodic mesh obeys \(\abs{\sin(p_k - a)} \ge 1/\ell\) (since \(a \ell = x/\sqrt{\ell} \le 1\)), so~\eqref{eq:sector-ir} bounds \(\sum_{p \notin \Pi_k} \norm{Y_p(0)}_2^2 / V^2 \le C_I / \ell\); testing the first inequality of~\eqref{eq:center-tests} with \(f = V^{-1}\mathbf{1}_{\Pi_k^c}\) and \(\lambda = \pm y \sqrt{V}\) (\(y > 0\)) yields \(\abs{\mathcal{C}_a(V^{-1}\mathbf{1}_{\Pi_k^c})}/\sqrt{V} \le y C_I/\ell + C_s/y\). Choosing \(y\) large enough for any prescribed tolerance and then letting \(\ell \to \infty\) shows that the off-plane contribution is \(o(\sqrt{V})\). Thus there exists \(\eta > 0\) such that for all sufficiently large \(\ell\),
\begin{equation}\label{eq:negative-response}
  \mathcal{C}_{x/\sqrt{V}}(V^{-1}) \le -\eta \sqrt{V}.
\end{equation}
Substituting \(\lambda = -y\sqrt{V}\) with \(2 y \eta \ge C_s + 2\) into the second inequality of~\eqref{eq:center-tests} yields, once \(2 y C_d \le \sqrt{V}\),
\begin{equation}\label{eq:hot-stiff-lb}
  \Upsilon_\ell \ge \frac{T}{y^2 x^2} > 0.
\end{equation}
Combining~\eqref{eq:hot-stiff-lb} with \(\Upsilon_\ell \le K_{\ell, T}^{(k, q)}(\ii\nu)\) and the common optical limit \(D \le 2t\,G(\omega_T(t, \mu_\rho))\) proves \(0 < \liminf_\ell \Upsilon_\ell \le \limsup_\ell \Upsilon_\ell \le D \le 2t\,G(\omega_T(t,\mu_\rho))\) across every axis and every matching canonical sequence, completing Theorem~\ref{thm:thermal}.

\section{Spatial Correlations in Finite Volume}\label{sec:spatial}

Local convergence gives \(g_\ell(x) \to g(x)\) for each fixed displacement \(x \in \Z^3\), followed by \(g(x) \to m\) as \(\abs{x} \to \infty\), which does not by itself govern correlations \(g_\ell(x_\ell, y_\ell)\) between sites whose periodic distance diverges together with \(\ell\), nor does it determine \(\min_{x \ne y} g_\ell(x, y)\) or the operator norm of \(g_\ell\) on the zero-sum subspace. Whereas reflection-positive site monotonicity at zero field yields pointwise lower bounds for selected separations growing proportionally to the torus size~\cite{lt2021}, we resolve all three spatial questions simultaneously in both ensembles, both temperature regimes, in the thermodynamic limit over all side lengths \(\ell \ge 4\), and at all interior densities through one unified construction.

\subsection{Dephasing between number sectors}\label{subsec:spatial-prep}

At positive temperature, all zero-twist finite-volume matrices \(g_\ell(x, y)\) are translation invariant, real, and nonnegative by entrywise nonnegativity of \(\ee^{-H_\ell/T}\) and \(P_N\). At zero temperature, let \(\psi\) be any grand-canonical ground vector (possibly a coherent superposition across adjacent sectors at a crossing). Inside any fixed sector, the connectedness argument of Section~\ref{subsec:canon-sectors} applied to \(\abs{\psi(\sigma)}\psi - \psi(\sigma)\abs{\psi}\) shows that \(\overline{\psi(\sigma)}\psi(\tau) \ge 0\) whenever \(\sigma, \tau\) share the same particle number, hence \(g_\ell(x, y) = \langle \psi, b_x^\dagger b_y \psi \rangle \in [0, \infty)\) even at a crossing. Replacing the pure state \(\psi\) by the block-diagonal density matrix \(\sum_n \lvert P_n \psi \rangle\langle P_n \psi \rvert\) preserves the expectations of all neutral local monomials (including all \(g_\ell(x, y)\)), annihilates the expectations of all charged monomials, remains translation invariant, and converges locally to the unique symmetric minimizer \(\omega_\star\). In the canonical thermal case, adding \(\mu N_\ell/V\) to \((T/V)\log Z_{N_\ell}(0)\) squeezes the variational functional \(T S/V - e_{t,\mu}\) at the matching grand-canonical field \(\mu\) between the field-adjusted expression \((T/V)\log Z_{N_\ell}(0) + \mu N_\ell/V\) and the full box pressure \(p_{\ell, T}(t, \mu)\), both of which converge to \(p_T(t, \mu)\).

\subsection{Layer exchange on alternating strips}\label{subsec:spatial-strip}

Let \(z_\ell \in \Lambda_\ell\) be any sequence of displacements whose periodic graph distance from the origin tends to infinity. Let \(k\) be an axis attaining the largest cyclic coordinate distance \(d_\ell = \min(z_{\ell, k}, \ell - z_{\ell, k})\) of \(z_\ell\), so \(d_\ell \to \infty\) and \(2 d_\ell \le \ell\). Label coordinate \(j \in \{0, \dots, \ell - 1\}\) along axis \(k\) by the parity of its strip index \(\chi(j) = \lfloor j/d_\ell \rfloor \bmod 2\), and let \(c(v)\) be the probability, under a uniform cyclic shift \(r \in \Z/\ell\Z\), that \(0\) and \(v\) carry different strip labels (Figure~\ref{fig:mechanisms}(b)). Without requiring \(d_\ell\) to divide \(\ell\), elementary counting yields
\begin{equation}\label{eq:strip-probs}
  c(z_\ell) \ge \frac{1}{2},
  \qquad
  c(e_i) \le \frac{2}{d_\ell},
  \qquad
  \abs{c(u + v) - c(u)} \le c(v).
\end{equation}
Indeed, at least one of the shifts by \(+d_\ell\) or \(-d_\ell\) stays inside \(\{0, \dots, \ell - 1\}\) and flips \(\chi\), while a unit step crosses only the strip interfaces and the periodic seam.

Take two independent copies of the translation-invariant finite-volume state, translate layer \(1\) by \(z_\ell\), exchange the two layers on alternating strips via the sitewise permutation \((x, b) \mapsto (x + b z_\ell,\, b \oplus \chi(r + x_k + b z_{\ell, k}))\), and average uniformly over \(r \in \Z/\ell\Z\). Because this is a convex mixture of site permutations preserving the \emph{total} particle number across both layers, the resulting two-layer state is translation invariant, keeps the single-site density unchanged, scales each marginal correlation by \(1 - c(v)\) (cutting at most \(2/d_\ell \to 0\) of nearest-neighbor hopping energy), and at \(T > 0\) has entropy at least twice the initial entropy by tensorization, permutation invariance, and concavity. Every subsequential infinite-volume limit therefore belongs to the two-copy minimizing face (at \(T = 0\)) or the two-copy equilibrium face at the matching field \(\mu\) (at \(T > 0\)).

Write \(M_{bc}(v) = \langle b_{0, b}^\dagger b_{v, c} \rangle\) in such a limiting two-copy state. Both at \(T = 0\) and at \(T > 0\), averaging a number-conserving folded matrix unit against its translates at an extremal point yields \(q(E_{ij})^2 \ge 0\) by mean clustering, so every number-conserving folded matrix element is real across the entire minimizing or equilibrium face. Since the folded single-layer ladder operators in layers \(0\) and \(1\) are complex conjugates, cross-layer hops satisfy \(M_{01}(v) = \overline{M_{10}(v)}\) for every \(v \ne 0\). Before the limit, \(M_{01}(v)\) equals \(c(z_\ell + v) g_\ell(z_\ell + v)\) while \(\overline{M_{10}(v)}\) equals \(c(z_\ell - v) g_\ell(z_\ell - v)\). Taking \(v = e_i\), using \(\abs{c(z_\ell \pm e_i) - c(z_\ell)} \le 2/d_\ell \to 0\), \(c(z_\ell) \ge 1/2\), and \(\abs{g_\ell} \le 1\) yields the two-step identity
\begin{equation}\label{eq:two-step}
  g_\ell(z_\ell + e_i) - g_\ell(z_\ell - e_i) \longrightarrow 0
  \qquad (i = 1, 2, 3).
\end{equation}

\subsection{Uniform convergence at large separations}\label{subsec:spatial-final}

Let \(q\) be any subsequential limit of \(g_\ell(z_\ell)\). By~\eqref{eq:two-step}, \(g_\ell(z_\ell + 2s e_1) \to q\) for every fixed \(s \in \Z\). Put \(m_\ell = V^{-1}\sum_x g_\ell(x) \to m\) and \(h_\ell(x) = g_\ell(x) - m_\ell\). Because subtracting the constant mode leaves nonnegative Fourier weights at every \(p \ne 0\), Bochner positivity applied to the \(n\) dilated lattice points \(x_j = 2 R j e_1\) (\(1 \le j \le n\), fixed integers \(n, R \ge 1\)) gives
\begin{equation}\label{eq:bochner-dilated}
  \Bigl\lvert \sum_{j, k = 1}^{n} h_\ell(z_\ell + x_j - x_k) \Bigr\rvert
  \le \RePart \sum_{j, k = 1}^{n} h_\ell(x_j - x_k).
\end{equation}
Sending \(\ell \to \infty\) along the subsequence first gives \(n^2 \abs{q - m}\) on the left and \(\sum_{j, k} \RePart(g(2R(j - k)e_1) - m)\) on the right. Then letting \(R \to \infty\) makes every off-diagonal term \(j \ne k\) tend to zero by the long-distance limit \(\lim_{\abs{x}\to\infty} g(x) = m\), leaving \(n^2 \abs{q - m} \le n(\rho - m)\). Since \(n \ge 1\) is arbitrary, \(q = m\). By contradiction, for every \(\varepsilon > 0\) there exists a finite set \(F \subset \Z^3\) such that \(\abs{g_\ell(x, y) - m} < \varepsilon\) for all sufficiently large \(\ell\) whenever \(y - x \notin \pi_\ell(F)\).

To locate the minimum off-diagonal correlation, take a single-layer state \(\eta\) sharing the neutral two-point function \(g\) with \(\abs{\eta(b_0)}^2 = m\) (an extremal minimizer at \(T = 0\), or a marginal of an extremal two-copy equilibrium at \(T > 0\)). On \(\eta \otimes \eta\), subtracting the cross-layer hops from the same-layer hops between \(0\) and \(v \ne 0\) equals \(2 P_{s, 0}^\dagger P_{s, v}\) in the folded basis; its matrix units preserve total particle number and \(\lvert s \rangle\)-parity, so positivity of number- and \(\lvert s \rangle\)-parity-preserving folded matrix elements gives \(2\RePart g(v) - 2m \ge 0\), i.e., \(g(v) \ge m\) for every \(v \ne 0\). Combining this lower bound with local convergence on the finitely many exceptions \(v \in F \setminus \{0\}\) and uniform convergence to \(m\) outside \(\pi_\ell(F)\) forces \(\min_{x \ne y} g_\ell(x, y) \to m\). Finally, splitting \(\sum_y \abs{g_\ell(0, y) - m}\) into \(\pi_\ell(F)\) (bounded by \(2\abs{F}\)) and its complement (bounded by \((\varepsilon/2)V\)) gives \(\sum_y \abs{g_\ell(x, y) - m} < \varepsilon V\) for all sufficiently large \(\ell\); subtracting \(m\) on any zero-sum vector \(f\) with \(\max_y \abs{f(y)} \le 1\) immediately yields~\eqref{eq:model-ortho}, completing Theorem~\ref{thm:spatial}.

\section{Discussion}\label{sec:discussion}

\subsection{Experimental relevance}\label{subsec:disc-physics}

The reflection-positivity infrared bound~\cite{fss1976,dls1978,kls1988,alssy2004} has dominated rigorous proofs of continuous symmetry breaking in quantum lattice models for nearly half a century, yet its symmetry requirements are structurally fragile: in the hard-core Bose gas (spin-\(1/2\) XY model), the standard particle--hole reflection-positivity argument relies on zero uniform longitudinal field and even torus periods~\cite{alssy2004,lssy2005} (see~\cite{biskup2009} for the general framework), and does not directly extend to nonzero chemical potential in the grand-canonical ensemble or to arbitrary fixed-number sequences \(N_\ell/\ell^3 \to \rho\) (even though a reflection-positive structure survives in the half-filled sector \(N = V/2\) on even tori after particle--hole conjugation on one half). The proofs developed here demonstrate that an alternative, purely operator-algebraic route built on two-copy folding, finite-difference sign rules, two-copy traces with spatial inversion, and layer exchange on alternating strips survives at every unsaturated field, every interior density, and every side length \(\ell \ge 4\), odd or even, while simultaneously controlling static superfluid stiffness and correlations between sites with diverging periodic separation.

From a condensed-matter perspective, the three-dimensional spin-\(1/2\) XY model in a longitudinal field describes two major experimental platforms:
\begin{enumerate}
  \item \emph{Hard-core bosons in three-dimensional optical lattices.} Strongly interacting ultracold bosonic atoms loaded into deep three-dimensional optical lattices are described by the Bose--Hubbard model~\cite{greiner2002,bdz2008}, whose large-\(U/t\) low-energy regime realizes the hard-core limit across tunable filling \(0 < \rho < 1\), where quantum Monte Carlo simulations map out the three-dimensional hard-core \(T\)--\(\mu\) phase diagram symmetric about half filling~\cite{cr2012}. Our canonical theorems (Theorems~\ref{thm:canonical-ground}, \ref{thm:ground-stiff}(3), \ref{thm:thermal}(4), and~\ref{thm:spatial}) establish rigorously that isolated fixed-particle-number preparations with arbitrary \(N_\ell/\ell^3 \to \rho \in (0, 1)\) develop genuine \(k = 0\) condensation (with unique macroscopic eigenvalue of the one-body density matrix), long-range coherence between sites with arbitrary diverging periodic separation, and positive periodic superfluid stiffness in the low-temperature region \(0 \le T/t \le r^2/1000\).
  \item \emph{Field-induced magnon condensation in quantum magnets.} In three-dimensional easy-plane spin-\(1/2\) magnets modeled by the simple-cubic XY Hamiltonian in an external field \(h\) below the saturation field \(h_c = 3J\)~\cite{kawashima2004}, the longitudinal magnetization \(m_z = \langle S_0^z \rangle = \rho - 1/2\) varies continuously with \(h\) while transverse XY ordering realizes field-induced magnon BEC~\cite{grt2008}. Theorems~\ref{thm:ground}(3)--(4) and~\ref{thm:thermal}(2)--(3) confirm unconditionally that the zero- and low-temperature equation of state is strictly increasing across the entire unsaturated band \(-3J < h < 3J\), carries the exact sign \(\mathrm{sgn}(\langle S_0^z \rangle) = \mathrm{sgn}(h)\), and sustains transverse ODLRO and positive spin stiffness at every field below saturation (at \(T = 0\) and in the field-dependent low-temperature region \(0 < T/t \le \xi^2/25000\)).
\end{enumerate}

\subsection{Open problems}\label{subsec:disc-open}

Several fundamental mathematical-physics questions remain open beyond the scope of the 37 theorems established here:
\begin{enumerate}
  \item \emph{Thermodynamic convergence of \(\Upsilon_\ell\).} In quantum Monte Carlo simulations of the three-dimensional simple-cubic quantum XY model, Majumder and Garg~\cite{mg2016} found that the superfluid stiffness and Drude weight agree within numerical accuracy at very low temperature, separate upon warming as spin-wave interactions grow, and both vanish at \(T_c\), reflecting the different orders of limits defining the two responses~\cite{swz1993}. Theorems~\ref{thm:ground-stiff} and~\ref{thm:thermal} prove \(0 < \liminf_\ell \Upsilon_\ell \le \limsup_\ell \Upsilon_\ell \le D \le 2tG\) in every axis and both ensembles, while whether \(\Upsilon_\ell\) converges and whether its limit equals \(D = \lim_{\nu\downarrow 0}\lim_{\ell\to\infty} K_\ell(\ii\nu)\) remain open at both \(T = 0\) and \(T > 0\).
  \item \emph{Uniform stiffness under cooling.} Our positive-temperature stiffness proof fixes \(T\) before taking \(\ell \to \infty\). In recent preprints restricted to the grand-canonical ensemble, combining the cooling-uniform condensate bound of~\cite[Theorem~1]{abylkairov2026} (which uses an outward-rounded cell certificate for one two-parameter inequality) with the conditional, temperature-independent hard-core stiffness bound on \(\Upsilon_\ell/(2t)\) of~\cite[Theorem~1]{dambrosio2026} gives a positive lower limit for the grand-canonical stiffness along positive cooling sequences \(T_\ell \downarrow 0\) at fixed unsaturated field; however, neither preprint establishes a stiffness bound for prescribed canonical sectors, and establishing a cooling-uniform positive stiffness lower bound within our present formalization (and in particular along every prescribed canonical sequence \(N_\ell/\ell^3 \to \rho \in (0, 1)\)) remains open.
  \item \emph{Sharp critical temperature scaling near saturation.} Our sufficient bounds \(T/t \le r^2/1000\) and \(T/t \le \xi^2/25000\) scale quadratically near the band edges, whereas quantum critical scaling predicts \(\abs{h_c(T) - h_c(0)} \propto T^{3/2}\)~\cite{kawashima2004} and dilute scaling \(T_c(\rho)/t \propto r^{2/3}\) as \(r \downarrow 0\) (with simulations giving \(T_c(1/2)/t \approx 2.02\) at half filling~\cite{cr2012}). In the canonical ensemble at fixed positive temperature, the recent preprint of Shmalo~\cite[Theorem~1.6]{shmalo2026} establishes canonical ODLRO at the \(r^{2/3}\) scale in the iterated bulk-then-distance limit \(\lim_{\abs{x}\to\infty}\lim_{\ell\to\infty} g_\ell(0, x)\) (leaving full-box canonical zero-mode positivity at \(T > 0\) open, while proving its convergence at \(T = 0\)). Taking that external lower bound on \(m\) as input into our fixed-temperature equivalence and rigidity theorems would transfer full-box condensation, diverging-separation convergence, and positive stiffness to that scale; a self-contained proof and formal verification of simultaneous condensation and stiffness bounds at the \(r^{2/3}\) scale, and of the sharp dilute prefactor of \(T_c(\rho)/t\), remain open.
  \item \emph{Nonzero density--density interaction \(K \ne 0\).} For hard-core bosons with an additional nearest-neighbor repulsion \(K \sum_{\langle x,y\rangle} n_x n_y\), a recent preprint by Mishra and Senthilkumar~\cite{ms2026} establishes canonical BEC at sufficiently low filling (including low positive temperatures). Extending simultaneous control of condensation and stiffness to the interacting XXZ model requires delineating where uniform superfluidity survives competition with checkerboard order and phase separation.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 37 public comparison targets underlying Theorems~\ref{thm:walks}--\ref{thm:spatial} have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (pinned Lean commit \code{611c117bfaf7b7ae} and Mathlib commit \code{fc4f59e577feb1a4}). The standalone Apache-2.0 repository \code{doped-spin-half-3d-xy-lean} (commit \code{c0960f6}) is publicly available at \url{https://github.com/takkyu2/doped-spin-half-3d-xy-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25768964}. No external theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point simulation, random sampling, or external numerical quadrature enters any proof. Every comparison target depends exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Concordance with the formal specification}\label{subsec:app-concordance}

The standalone package contains 275 tracked files totaling 1,845,448 bytes (1.76~MiB), including 250 Lean \code{module} files (38,313 physical lines; maximum 995 lines in \code{CubicXY/Paths.lean}): \code{Challenge.lean}, \code{Solution.lean}, \code{Axioms.lean}, and 247 modules in \code{CubicXY/}. All 248 modules in the solution closure (\code{Solution.lean} plus all 247 modules under \code{CubicXY/}) are transitively imported by \code{Solution.lean}, with zero unused modules.

The independent specification \code{Challenge.lean} (903 physical lines, 47,060 bytes) imports only \code{Mathlib}, reproduces the public model definitions from \code{CubicXY/Statement.lean} and the seven model extension modules (\code{SectorModel}, \code{TwistModel}, \code{HeatModel}, \code{ThermalState}, \code{ThermalKernel}, \code{ThermalOrder}, \code{DistanceModel}) verbatim, and places 37 private statement slots (\code{private axiom spec_*}) strictly inside \code{Challenge.lean}. The proof entry point \code{Solution.lean} never imports \code{Challenge.lean}, proves 36 of the 37 targets directly while re-exporting \code{CubicXY.six_returns} from \code{CubicXY/Series.lean}, and contains zero \code{sorry}, \code{admit}, \code{native_decide}, or custom axioms. Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} map all 37 comparison targets in \code{comparator.json} order to Theorems~\ref{thm:walks}--\ref{thm:spatial}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between comparison targets 1--20 in \code{comparator.json} (namespace \code{CubicXY}) and the numbered results of Section~\ref{sec:model}.}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{CubicXY.*}) & Paper result & Statement summary \\
\midrule
1 & \code{six_returns} & Thm.~\ref{thm:walks}(1) & Exact rational values of \(R_0, \dots, R_5\) (in \code{CubicXY/Series.lean}) \\
2 & \code{walk_decay} & Thm.~\ref{thm:walks}(2) & Polynomial return decay \(9 n^3 R_n^2 < 1\) for all \(n \ge 2\) \\
3 & \code{walk_tail} & Thm.~\ref{thm:walks}(2) & Summability and bound \(\sum_{n<N} R_n \le 27413/20736 + 3/10\) \\
4 & \code{dispersion_returns} & Thm.~\ref{thm:walks}(3) & Exact torus moments \([\gamma(dp)^{2n}] = R_n\) for \(d \in \Nat_{>0}\), \(2nd < \ell\) \\
5 & \code{thermal_dual} & Thm.~\ref{thm:walks}(4) & Scalar Young-type thermal duality inequality~\eqref{eq:thermal-dual} \\
6 & \code{nonvacuity} & Thm.~\ref{thm:ground}(1) & Existence of finite ground vectors and bulk cluster states \\
7 & \code{thermodynamic} & Thm.~\ref{thm:ground}(1) & Box-pressure limit \(p_0(t,\mu)\) and existence of TI minimizers \\
8 & \code{periodic} & Thm.~\ref{thm:ground}(1) & Every periodic bulk cluster state minimizes \(e_{t,\mu}\) (\(t > 0\)) \\
9 & \code{interior} & Thm.~\ref{thm:ground}(2) & Strict interior filling \(0 < \rho < 1\) in \((-6t, 6t)\) \\
10 & \code{neutral} & Thm.~\ref{thm:ground}(2) & Agreement of minimizers on number-conserving observables and uniform convergence in finite volume \\
11 & \code{cooling} & Thm.~\ref{thm:ground}(2) & Unique symmetric minimizer; joint and iterated Gibbs cooling limits \\
12 & \code{smooth_pressure} & Thm.~\ref{thm:ground}(3) & \(C^1\) ground pressure, \(\partial_\mu p_0 = \rho\), and saturation edge limits \\
13 & \code{optical_limit} & Thm.~\ref{thm:ground}(4) & Isotropy \(G \in (0, r]\) and optical Drude bounds \(2tm^2/G \le D \le 2tG\) \\
14 & \code{equation_of_state} & Thm.~\ref{thm:ground}(3) & Strict monotonicity and bijection \(\rho_0(t, \cdot) : (-6t,6t) \to (0,1)\) \\
15 & \code{longitudinal_sign} & Thm.~\ref{thm:ground}(3) & Sign law \(\mathrm{sgn}(\rho - \half) = \mathrm{sgn}(\mu)\) on \((-6t, 6t)\) (the sign law extends to \(\R\) by saturation) \\
16 & \code{ground_order} & Thm.~\ref{thm:ground}(4) & Ground BEC \(m > r/300, \xi/1200\), long-distance limit, uniform \(n_0/V \to m\) \\
17 & \code{ground_drude} & Thm.~\ref{thm:ground}(4) & Strict ground optical Drude lower bound \(D > 2tr/300^2 > 0\) \\
18 & \code{ground_sectors} & Thm.~\ref{thm:canonical-ground}(1) & Supporting field for every \(0 \le N \le V\); crossings \(n \le m+1\) \\
19 & \code{real_finite_order} & Thm.~\ref{thm:canonical-ground}(1) & Reality of the zero-momentum occupation per site in every ground vector \\
20 & \code{canonical_ground} & Thm.~\ref{thm:canonical-ground}(2) & Arbitrary single-sector ground limit, BEC, and bare-Hamiltonian \(D\) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between comparison targets 21--37 in \code{comparator.json} (namespace \code{CubicXY}) and the numbered results of Section~\ref{sec:model}.}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{CubicXY.*}) & Paper result & Statement summary \\
\midrule
21 & \code{finite_twist} & Thm.~\ref{thm:ground-stiff}(1) & Twist regularity and \(0 \le \Upsilon_\ell \le K_{\ell,0}(\ii\nu)\) (some fixed-\(N\) GC / all canonical \(\psi\)) \\
22 & \code{ground_stiffness} & Thm.~\ref{thm:ground-stiff}(2) & Grand-canonical \(0 < 2t(m/6)^4 \le \liminf \Upsilon_\ell \le \limsup \Upsilon_\ell \le D\) \\
23 & \code{canonical_stiffness} & Thm.~\ref{thm:ground-stiff}(3) & Canonical \(0 < 2t(m/6)^4 \le \liminf \Upsilon_\ell \le \limsup \Upsilon_\ell \le D\) \\
24 & \code{thermal_pressure} & Thm.~\ref{thm:thermal}(1) & Periodic thermal pressure \(p_T\) for \(T > 0\) with \(p_0 \le p_T \le p_0 + T\log 2\) \\
25 & \code{thermal_equation} & Thm.~\ref{thm:thermal}(2) & \(C^1\) thermal pressure, strict bijection \(\rho_T : \R \to (0,1)\), sign law (\(0 < T \le t\)) \\
26 & \code{thermal_canonical} & Thm.~\ref{thm:thermal}(2) & Arbitrary-sector local convergence and Legendre pressure (\(0 < T \le t\)) \\
27 & \code{thermal_twist} & Thm.~\ref{thm:thermal}(1) & Thermal twist regularity and \(0 \le \Upsilon_\ell \le K_{\ell,T}(\ii\nu)\) (\(t, T, \nu > 0\), admissible \(q\)) \\
28 & \code{thermal_optics} & Thm.~\ref{thm:thermal}(2) & Common thermal optical limit \(D \in [0, 2tG]\) across axes and ensembles (\(0 < T \le t\)) \\
29 & \code{thermal_order} & Thm.~\ref{thm:thermal}(2),(4) & Long-distance limit and \(n_0/V \to m\); \(m > r/300\) for \(T/t \le r^2/1000\) \\
30 & \code{thermal_field_order} & Thm.~\ref{thm:thermal}(3) & Field window \(T/t \le \xi^2/25000 \implies r \ge \xi/5,\ m > \xi/1200\) \\
31 & \code{thermal_fixed_order} & Thm.~\ref{thm:thermal}(4) & Density window \(T/t \le r^2/1000\): canonical local and \(n_0/V \to m\) BEC \\
32 & \code{thermal_field_stiffness} & Thm.~\ref{thm:thermal}(3) & Field window: \(0 < \liminf \Upsilon_\ell \le \limsup \Upsilon_\ell \le D \le 2tG\) \\
33 & \code{thermal_fixed_stiffness} & Thm.~\ref{thm:thermal}(4) & Density window: canonical and grand-canonical stiffness and \(D > 0\) \\
34 & \code{ground_distances} & Thm.~\ref{thm:spatial}(1) & Uniform ground \code{SpatialAt} control across crossings in \((-6t, 6t)\) \\
35 & \code{canonical_distances} & Thm.~\ref{thm:spatial}(1) & Canonical ground \code{SpatialAt} control for every sequence at \(\rho_0(t,\mu)\) \\
36 & \code{thermal_distances} & Thm.~\ref{thm:spatial}(2) & Full-trace thermal \code{SpatialAt} control for \(0 < T \le t\) and \(\mu \in \R\) \\
37 & \code{thermal_fixed_distances} & Thm.~\ref{thm:spatial}(2) & Single-sector thermal \code{SpatialAt} for every sequence at \(\rho_T(t,\mu)\) (\(0 < T \le t\)) \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Lean module map}\label{subsec:app-modules}

To keep the main exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} free of code identifiers, Tables~\ref{tab:module-map-a} and~\ref{tab:module-map-b} map each section of this manuscript to its corresponding declarations and proof modules in the companion repository.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map (Part~I: Sections~\ref{sec:model}--\ref{sec:canonical-stiffness}, covering model definitions, cubic walks, zero-temperature condensation, canonical sectors, and ground-state stiffness).}
\label{tab:module-map-a}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules (\code{CubicXY/*}) and principal declarations \\
\midrule
\S\ref{sec:model} & Model definitions, ensembles, twists, optics, spatial property & \code{Challenge.lean} and the eight specification modules \code{Statement}, \code{SectorModel}, \code{TwistModel}, \code{HeatModel}, \code{ThermalState}, \code{ThermalKernel}, \code{ThermalOrder}, \code{DistanceModel}: \code{returnCount}, \code{walkMoment}, \code{Site}, \code{hamiltonian}, \code{Ground}, \code{TI}, \code{Minimizes}, \code{pressure}, \code{condensate}, \code{kubo}, \code{Optical}, \code{drude}, \code{filling}, \code{band}, \code{Fixed}, \code{Canonical}, \code{DensitySeq}, \code{FixedOptical}, \code{stress}, \code{phaseH}, \code{groundFree}, \code{helicity}, \code{TwistRegular}, \code{Stiffness}, \code{hotBox}, \code{hotPressure}, \code{numberMask}, \code{hotWeight}, \code{fixedHeat}, \code{hotFree}, \code{hotState}, \code{hotFilling}, \code{thermalFilter}, \code{hotKubo}, \code{HotOptical}, \code{hotRowMean}, \code{hotMatrix}, \code{SpatialAt} \\
\S\ref{sec:ground-order} & Cubic walks, singular envelopes, thermal duality, ground BEC and optics & \code{Convolution}, \code{CharMoments}, \code{Return}, \code{Series}, \code{Grid}, \code{Green}, \code{Envelope}, \code{FoldSums}, \code{Signs}, \code{Integrals}, \code{Dual}, \code{Tangent}, \code{Polynomial}, \code{Dilute}, \code{Support}, \code{Corners}, \code{Budget}, \code{Total}; adapted 3D foundation \code{LocalAlgebra}, \code{FiniteState}, \code{Symmetry}, \code{Fold}, \code{Exchange}, \code{Paths}, \code{Agreement}, \code{Characters}, \code{Clustering}, \code{Comparison}, \code{Condensation}, \code{Shell}, \code{Fourier}, \code{Gibbs}, \code{Pressure}, \code{SectorSigns}, \code{Thermodynamics}, \code{Variation}, \code{Moments}, \code{CurrentBounds}, \code{Kubo}, \code{SpectralLines}, \code{OpticalResponse}; ground BEC and parity removal \code{Atom}, \code{AtomLimit}, \code{BEC}, \code{Crossings}, \code{GroundClaims} \\
\S\ref{sec:canonical-stiffness} & Canonical crossings, analytic branches, ground stiffness & \code{Occupied}, \code{FoldKernel}, \code{FoldSupport}, \code{NoSkip}, \code{Selection}, \code{Moving}, \code{MovingResponse}, \code{FieldIndependence}, \code{Canonical}, \code{CanonicalClaims}, \code{Block}, \code{AnalyticRoot}, \code{Branch}, \code{GapNear}, \code{LeastBranch}, \code{EvenTwist}, \code{EvenMin}, \code{MinBranches}, \code{BranchesCalc}, \code{StaticProbe}, \code{Tag}, \code{Tagged}, \code{Anchor}, \code{AnchorSums}, \code{ClearLine}, \code{ClearLimit}, \code{GroundStiffness} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map (Part~II: Sections~\ref{sec:thermal}--\ref{sec:spatial}, covering positive-temperature equilibrium, reflected-trace stiffness, and moving-pair spatial control).}
\label{tab:module-map-b}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules (\code{CubicXY/*}) \\
\midrule
\S\ref{sec:thermal} & Thermal pressure, sign rule, strict EOS, canonical equivalence, thermal optics and grand BEC & \code{Densities}, \code{Peierls}, \code{EntropyDual}, \code{MixCost}, \code{FactorTrace}, \code{Tiling}, \code{Buffer}, \code{PackingBound}, \code{EntropyRate}, \code{ThermalTorus}, \code{HeatLaw}, \code{ThermalPressure}, \code{TwoEntropy}, \code{TensorEntropy}, \code{PairFace}, \code{Reach}, \code{CoreReach}, \code{PulseSlope}, \code{Turn}, \code{LieStep}, \code{DyadicTrace}, \code{TraceBall}, \code{Golden}, \code{Events}, \code{Divide}, \code{Neighborhood}, \code{EventBound}, \code{Marked}, \code{Cuts}, \code{CutBound}, \code{CutTrace}, \code{Placement}, \code{RotateLoss}, \code{PositiveEntry}, \code{HotSign}; \code{ThermalBlank}, \code{HotEven}, \code{HotReality}, \code{HotNeutral}, \code{HotState}, \code{HotSymmetry}, \code{Bernoulli}, \code{Untouched}, \code{Unmarked}, \code{TiltPart}, \code{StrictHeat}, \code{HeatDensity}; \code{Masks}, \code{Levels}, \code{Entries}, \code{OneTransition}, \code{JumpCost}, \code{Ratios}, \code{SectorSums}, \code{SectorThermal}, \code{Restricted}, \code{BestSector}, \code{LocalEquivalence}; \code{ExpTangent}, \code{SpectralTangent}, \code{TraceTangent}, \code{GrandCurve}, \code{HeatArc}, \code{ThermalDisk}, \code{Majorant}, \code{ArcUnder}, \code{ThermalCurve}, \code{FiniteHeat}, \code{FilterEntries}, \code{ThermalWeave}, \code{KernelWeights}, \code{OddKernel}, \code{PackLines}, \code{HotPairs}, \code{FiniteProbe}, \code{ThermalLines}, \code{CubicMotion}, \code{HotMeasure}, \code{HotOptics}; \code{HeatMean}, \code{ThermalStrength}, \code{HeatSchwarz}, \code{Stack}, \code{StackLaw}, \code{HeatFourth}, \code{GateResponse}, \code{ModeGates}, \code{HeatLinks}, \code{DoubleArc}, \code{SplitArc}, \code{Strike}, \code{AuxThermal}, \code{HotFourier}, \code{MinorityMode}, \code{HotCommutator}, \code{HotFourth}, \code{HotClipping}, \code{GrandDecay}, \code{HeatIdentify}, \code{GrandCorner}, \code{HeatZ}, \code{GrandMajor}, \code{GrandBEC}, \code{GrandWidth} \\
\S\ref{sec:thermal-stiffness} & Reflected trace, single-sector thermal BEC and stiffness & \code{MixerEntries}, \code{MirrorSign}, \code{MirrorBoundary}, \code{MirrorTrace}, \code{Bending}, \code{PhaseCone}, \code{PhaseMatrix}, \code{PhaseCurvature}, \code{TwistLoss}, \code{ColorStrip}, \code{DuhamelPath}, \code{DuhamelSecond}, \code{AdFlow}, \code{OrbitCost}, \code{OrbitOverlap}, \code{Radius}, \code{SpinPackets}, \code{Slab}, \code{SlabInsert}, \code{SlabBound}, \code{SourceBound}, \code{WindowState}, \code{WindowBudget}, \code{MirrorMode}, \code{CentreGram}, \code{CentreTest}, \code{RootPlate}, \code{LetterCost}, \code{FourLetters}, \code{ThermalShift}, \code{ThermalSquare}, \code{OverlapShift}, \code{OverlapCost}, \code{SectorInfrared}, \code{SectorPeak}, \code{SectorClip}, \code{SectorAtom}, \code{FixedBEC}, \code{PlateClose}, \code{RibbonBound}, \code{RibbonTail}, \code{PoleProbe}, \code{FaceColour}, \code{HotRigidity} \\
\S\ref{sec:spatial} & Strip exchange, moving pairs, minimum, single mode & \code{BlockState}, \code{ColdReality}, \code{Escape}, \code{Stripe}, \code{SwitchTorus}, \code{SwitchPairs}, \code{SwitchEntropy}, \code{SwitchLimit}, \code{MirrorHop}, \code{TwoStep}, \code{WindowMode}, \code{Spread}, \code{Far}, \code{UniformFar}, \code{PairFloor}, \code{RowWindow}, \code{TrackModels}, \code{Spatial} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Dual-kernel verification record}\label{subsec:app-record}

Full single-pass mechanical verification was executed on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3.12.3, \code{bubblewrap}~0.12.0) on December~28, 2026 (03:03:15Z--03:17:26Z UTC, verbatim log archived at \code{docs/verification/clean37.log} in the companion repository):
\begin{itemize}
  \item \emph{Clean build and audits (\code{VERIFY_JOBS=2 bash scripts/verify.sh}).} Exit status~\code{0} in 851.37~s total wall time (fresh project build 592.55~s, zero errors, zero warnings; peak sampled process-tree RSS 7,486,416~KiB \(\approx\) 7.14~GiB; single-process max RSS 3,753,968~KiB). \code{scripts/audit.py} confirmed all 250 \code{module} files, verbatim preamble match between \code{Challenge.lean} and the eight specification modules, all 37 private statement slots, zero forbidden primitives, and \code{trust_level: high} across all nine pinned manifest dependencies. \code{Axioms.lean} checked all 37 signatures and confirmed all 177 audited declarations depend exclusively on \code{[propext, Classical.choice, Quot.sound]} (transcript SHA-256 prefix \code{873b97b78594}, reconfirmed byte-for-byte after rebasing in \code{docs/verification/rebased37.log}).
  \item \emph{Dual-kernel Lake Comparator replay (\code{scripts/compare.sh}).} Exit status~\code{0} in 256.32~s inside \code{bubblewrap} (using a temporary kernel configuration while keeping \code{comparator.json} free of \code{external_kernels}). Both the independent checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, accepting 72,640 exported declarations within a 16.01~s sampling span) and Lean~4.36.0's default kernel (183.12~s sampling span) accepted all 37 targets (\code{Your solution is okay!}).
  \item \emph{Independent integer cross-check and standalone integrity.} \code{scripts/finite.py} evaluates three-dimensional nearest-neighbor random-walk counts through 10 steps by exact integer convolution and confirms \(R_0, \dots, R_5\) and their sum \(27413/20736\) without floating point or randomness. The archived Linux verification logs record the source tree at developer revision \code{c1242e23} (263 proof, configuration, and script inputs with raw SHA-256 prefix \code{8961854a}; \code{Challenge.lean} 47,026~bytes), whereas the standalone repository (\code{c0960f6}, 275 tracked files; \code{Challenge.lean} 47,060~bytes) updates documentation, Palomar~v0.4 metadata, and Lean comment headers without altering non-comment proof code; \code{scripts/check.py --manifest} independently confirms the comment-stripped Lean digest \code{9ead20e961b6c7ac} across all 250 \code{.lean} files, and offline \code{PalomarSubmission} static validation (\code{e6254aed}) passed cleanly.
\end{itemize}
No external registry verdict or independent peer review is claimed, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} carries no separate machine certification beyond the Lean proof terms.

\end{document}